\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathptmx}

\usepackage{helvet}
\usepackage{microtype}
\usepackage[headings]{fullpage}
\usepackage{tikz}
\usetikzlibrary{arrows}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\numberwithin{equation}{section}
\DeclareRobustCommand{\PDEkeywords}[1]{\par\medskip\noindent\textbf{Keywords.} #1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\definecolor{FBink}{RGB}{0,0,0}
\definecolor{FBaxis}{RGB}{0,0,0}
\definecolor{FBouter}{RGB}{0,0,0}
\definecolor{FBpos}{RGB}{255,203,203}
\definecolor{FBneg}{RGB}{255,0,0}
\definecolor{FBnorm}{RGB}{0,0,0}
\definecolor{FBred}{RGB}{255,0,0}
\definecolor{FBhatch}{RGB}{215,215,215}
\newcommand{\FBBackground}{%
  \fill[white] (-80,-80) rectangle (105,80);
  \foreach \k in {-170,-165,...,45}{%
    \draw[FBhatch,line width=.56pt] (\k,80)--++(160,-160);
  }%
}
\tikzset{fbcurve/.style={draw=FBred,line width=1.11pt,line cap=round,line join=round},
         fbtangent/.style={draw=FBaxis,line width=.65pt,dash pattern=on 3pt off 2.3pt},
         fbvector/.style={draw=FBnorm,->,>=stealth',line width=1.02pt},
         fbpanel/.style={text=FBink,font=\fontsize{11}{13}\selectfont}}

\def\FBJump{(37.54235,-63.00000)
  .. controls (34.02170,-60.00000) and (30.74198,-57.00000) .. (27.70576,-54.00000)
  .. controls (24.33219,-50.66667) and (21.25922,-47.33333) .. (18.49062,-44.00000)
  .. controls (15.72203,-40.66667) and (13.25780,-37.33333) .. (11.10205,-34.00000)
  .. controls (9.16187,-31.00000) and (7.47155,-28.00000) .. (6.03438,-25.00000)
  .. controls (4.91658,-22.66667) and (3.95192,-20.33333) .. (3.14211,-18.00000)
  .. controls (2.56367,-16.33333) and (2.06424,-14.66667) .. (1.64449,-13.00000)
  .. controls (1.30869,-11.66667) and (1.02389,-10.33333) .. (0.79047,-9.00000)
  .. controls (0.61540,-8.00000) and (0.46923,-7.00000) .. (0.35213,-6.00000)
  .. controls (0.27407,-5.33333) and (0.20893,-4.66667) .. (0.15676,-4.00000)
  .. controls (0.11242,-3.43333) and (0.07746,-2.86667) .. (0.05191,-2.30000)
  .. controls (0.03688,-1.96667) and (0.02511,-1.63333) .. (0.01660,-1.30000)
  .. controls (0.01149,-1.10000) and (0.00757,-0.90000) .. (0.00482,-0.70000)
  .. controls (0.00330,-0.59000) and (0.00215,-0.48000) .. (0.00135,-0.37000)
  .. controls (0.00089,-0.30667) and (0.00054,-0.24333) .. (0.00032,-0.18000)
  .. controls (0.00019,-0.14333) and (0.00010,-0.10667) .. (0.00005,-0.07000)
  .. controls (0.00003,-0.05333) and (0.00001,-0.03667) .. (0.00000,-0.02000)
  .. controls (0.00000,-0.01333) and (0.00000,-0.00667) .. (0.00000,0.00000)
  .. controls (0.00000,0.00667) and (-0.00000,0.01333) .. (-0.00000,0.02000)
  .. controls (-0.00001,0.03667) and (-0.00003,0.05333) .. (-0.00005,0.07000)
  .. controls (-0.00010,0.10667) and (-0.00019,0.14333) .. (-0.00032,0.18000)
  .. controls (-0.00054,0.24333) and (-0.00089,0.30667) .. (-0.00135,0.37000)
  .. controls (-0.00215,0.48000) and (-0.00331,0.59000) .. (-0.00482,0.70000)
  .. controls (-0.00758,0.90000) and (-0.01152,1.10000) .. (-0.01665,1.30000)
  .. controls (-0.02519,1.63333) and (-0.03702,1.96667) .. (-0.05216,2.30000)
  .. controls (-0.07789,2.86667) and (-0.11315,3.43333) .. (-0.15800,4.00000)
  .. controls (-0.21075,4.66667) and (-0.27677,5.33333) .. (-0.35609,6.00000)
  .. controls (-0.47508,7.00000) and (-0.62402,8.00000) .. (-0.80309,9.00000)
  .. controls (-1.04186,10.33333) and (-1.33422,11.66667) .. (-1.68056,13.00000)
  .. controls (-2.11349,14.66667) and (-2.63077,16.33333) .. (-3.23318,18.00000)
  .. controls (-4.07655,20.33333) and (-5.08676,22.66667) .. (-6.26578,25.00000)
  .. controls (-7.78166,28.00000) and (-9.57658,31.00000) .. (-11.65452,34.00000)
  .. controls (-13.96334,37.33333) and (-16.62156,40.66667) .. (-19.63436,44.00000)
  .. controls (-22.64715,47.33333) and (-26.01452,50.66667) .. (-29.74145,54.00000)
  .. controls (-33.09568,57.00000) and (-36.74115,60.00000) .. (-40.68138,63.00000)}
\def\FBLogProfiles{(15.21370,-63.00000)
  .. controls (14.35763,-60.00000) and (13.51466,-57.00000) .. (12.68595,-54.00000)
  .. controls (11.76515,-50.66667) and (10.86193,-47.33333) .. (9.97843,-44.00000)
  .. controls (9.09493,-40.66667) and (8.23112,-37.33333) .. (7.39023,-34.00000)
  .. controls (6.63343,-31.00000) and (5.89514,-28.00000) .. (5.17921,-25.00000)
  .. controls (4.62238,-22.66667) and (4.07905,-20.33333) .. (3.55239,-18.00000)
  .. controls (3.17620,-16.33333) and (2.80851,-14.66667) .. (2.45136,-13.00000)
  .. controls (2.16564,-11.66667) and (1.88664,-10.33333) .. (1.61628,-9.00000)
  .. controls (1.41351,-8.00000) and (1.21558,-7.00000) .. (1.02409,-6.00000)
  .. controls (0.89643,-5.33333) and (0.77163,-4.66667) .. (0.65066,-4.00000)
  .. controls (0.54783,-3.43333) and (0.44773,-2.86667) .. (0.35172,-2.30000)
  .. controls (0.29525,-1.96667) and (0.24019,-1.63333) .. (0.18731,-1.30000)
  .. controls (0.15558,-1.10000) and (0.12463,-0.90000) .. (0.09494,-0.70000)
  .. controls (0.07861,-0.59000) and (0.06266,-0.48000) .. (0.04734,-0.37000)
  .. controls (0.03852,-0.30667) and (0.02990,-0.24333) .. (0.02165,-0.18000)
  .. controls (0.01687,-0.14333) and (0.01221,-0.10667) .. (0.00781,-0.07000)
  .. controls (0.00581,-0.05333) and (0.00385,-0.03667) .. (0.00204,-0.02000)
  .. controls (0.00131,-0.01333) and (0.00000,-0.00667) .. (0.00000,0.00000)
  .. controls (0.00000,0.00667) and (0.00131,0.01333) .. (0.00204,0.02000)
  .. controls (0.00385,0.03667) and (0.00581,0.05333) .. (0.00781,0.07000)
  .. controls (0.01221,0.10667) and (0.01687,0.14333) .. (0.02165,0.18000)
  .. controls (0.02990,0.24333) and (0.03852,0.30667) .. (0.04734,0.37000)
  .. controls (0.06266,0.48000) and (0.07861,0.59000) .. (0.09494,0.70000)
  .. controls (0.12463,0.90000) and (0.15558,1.10000) .. (0.18731,1.30000)
  .. controls (0.24019,1.63333) and (0.29525,1.96667) .. (0.35172,2.30000)
  .. controls (0.44773,2.86667) and (0.54783,3.43333) .. (0.65066,4.00000)
  .. controls (0.77163,4.66667) and (0.89643,5.33333) .. (1.02409,6.00000)
  .. controls (1.21558,7.00000) and (1.41351,8.00000) .. (1.61628,9.00000)
  .. controls (1.88664,10.33333) and (2.16564,11.66667) .. (2.45136,13.00000)
  .. controls (2.80851,14.66667) and (3.17620,16.33333) .. (3.55239,18.00000)
  .. controls (4.07905,20.33333) and (4.62238,22.66667) .. (5.17921,25.00000)
  .. controls (5.89514,28.00000) and (6.63343,31.00000) .. (7.39023,34.00000)
  .. controls (8.23112,37.33333) and (9.09493,40.66667) .. (9.97843,44.00000)
  .. controls (10.86193,47.33333) and (11.76515,50.66667) .. (12.68595,54.00000)
  .. controls (13.51466,57.00000) and (14.35763,60.00000) .. (15.21370,63.00000)}
\def\FBFlat{(0,-63) -- (0,63)}
\newcommand{\FBWindow}[1]{%
  \begin{scope}
    \clip (0,0) circle (61pt);
    \FBBackground
    \fill[FBpos] #1 -- (70,63) -- (70,-63) -- cycle;
    \begin{scope}
      \clip (-62,0) rectangle (0,62);
      \clip #1 -- (70,63) -- (70,-63) -- cycle;
      \foreach \k in {-125,-120,...,0}{%
        \draw[FBneg,line width=.53pt] (\k,0)--++(65,65);
      }
    \end{scope}
    \draw[fbtangent] (0,-63)--(0,63);
    \draw[fbcurve] #1;
  \end{scope}
  \draw[FBouter,line width=.72pt] (0,0) circle (61pt);
  \draw[fbvector] (0,0)--(34,0);
  \node[text=FBnorm,above] at (22,1.5) {$e_1$};
  \fill[FBink] (0,0) circle (1.5pt);
  \node[below left,fill=white,inner sep=.7pt] at (-1.5,-2) {$0$};
  \node[text=FBnorm] at (35,-24) {$D$};
}
\newcommand{\FBProfiles}{%
\begin{tikzpicture}[x=1pt,y=1pt,fbpanel,every node/.style={inner sep=1.3pt}]
  \begin{scope}[xshift=0pt]
    \node at (0,76) {\textbf{(a)}\enspace Half-plane};
    \FBWindow{\FBFlat}
    \node at (0,-76) {Real analytic};
  \end{scope}
  \begin{scope}[xshift=165pt]
    \node at (0,76) {\textbf{(b)}\enspace Sign-changing source};
    \FBWindow{\FBJump}
    \node[fill=FBpos,inner sep=.25pt] at (-10,44) {$-$};
    \node at (0,-76) {$C^{1,1}\setminus C^2$};
  \end{scope}
  \begin{scope}[xshift=330pt]
    \node at (0,76) {\textbf{(c)}\enspace Logarithmic modulus};
    \FBWindow{\FBLogProfiles}
    \node at (0,-76) {$C^1\setminus C^{1,\alpha}$ for every $0<\alpha<1$};
  \end{scope}
  \begin{scope}[yshift=-102pt,font=\fontsize{10}{12}\selectfont]
    \draw[fbcurve] (-54,0)--(-36,0);
    \node[right] at (-32,0) {$\partial D$};
    \draw[fbtangent] (2,0)--(22,0);
    \node[right] at (26,0) {$x=0$};
    \filldraw[fill=FBpos,draw=FBouter,line width=.35pt] (77,-4) rectangle (89,4);
    \node[right] at (93,0) {$x\chi_D>0$};
    \begin{scope}
      \clip (156,-4) rectangle (168,4);
      \fill[FBpos] (156,-4) rectangle (168,4);
      \foreach \k in {148,153,...,168}{%
        \draw[FBneg,line width=.53pt] (\k,-4)--++(8,8);
      }
    \end{scope}
    \draw[FBouter,line width=.35pt] (156,-4) rectangle (168,4);
    \node[right] at (172,0) {$x\chi_D<0$};
    \node[right] at (231,0) {Horizontal scale in (b) enlarged $100$ times.};
  \end{scope}
\end{tikzpicture}%
}

\definecolor{FBshort}{RGB}{0,0,0}
\definecolor{FBlong}{RGB}{255,0,0}
\def\FBLogNormals{(32.78981,-76.00000)
  .. controls (31.79844,-74.33333) and (30.82409,-72.66667) .. (29.86658,-71.00000)
  .. controls (28.33455,-68.33333) and (26.84562,-65.66667) .. (25.39930,-63.00000)
  .. controls (23.77219,-60.00000) and (22.19901,-57.00000) .. (20.67974,-54.00000)
  .. controls (18.99166,-50.66667) and (17.37009,-47.33333) .. (15.81632,-44.00000)
  .. controls (14.26255,-40.66667) and (12.77650,-37.33333) .. (11.36162,-34.00000)
  .. controls (10.08822,-31.00000) and (8.87239,-28.00000) .. (7.71942,-25.00000)
  .. controls (6.82266,-22.66667) and (5.96389,-20.33333) .. (5.14800,-18.00000)
  .. controls (4.56523,-16.33333) and (4.00433,-14.66667) .. (3.46864,-13.00000)
  .. controls (3.04009,-11.66667) and (2.62763,-10.33333) .. (2.23445,-9.00000)
  .. controls (1.93957,-8.00000) and (1.65551,-7.00000) .. (1.38493,-6.00000)
  .. controls (1.20454,-5.33333) and (1.03014,-4.66667) .. (0.86333,-4.00000)
  .. controls (0.72154,-3.43333) and (0.58516,-2.86667) .. (0.45644,-2.30000)
  .. controls (0.38073,-1.96667) and (0.30764,-1.63333) .. (0.23843,-1.30000)
  .. controls (0.19690,-1.10000) and (0.15674,-0.90000) .. (0.11872,-0.70000)
  .. controls (0.09780,-0.59000) and (0.07753,-0.48000) .. (0.05827,-0.37000)
  .. controls (0.04719,-0.30667) and (0.03643,-0.24333) .. (0.02625,-0.18000)
  .. controls (0.02036,-0.14333) and (0.01464,-0.10667) .. (0.00931,-0.07000)
  .. controls (0.00689,-0.05333) and (0.00454,-0.03667) .. (0.00239,-0.02000)
  .. controls (0.00153,-0.01333) and (0.00000,-0.00667) .. (0.00000,0.00000)
  .. controls (0.00000,0.00667) and (0.00153,0.01333) .. (0.00239,0.02000)
  .. controls (0.00454,0.03667) and (0.00689,0.05333) .. (0.00931,0.07000)
  .. controls (0.01464,0.10667) and (0.02036,0.14333) .. (0.02625,0.18000)
  .. controls (0.03643,0.24333) and (0.04719,0.30667) .. (0.05827,0.37000)
  .. controls (0.07753,0.48000) and (0.09780,0.59000) .. (0.11872,0.70000)
  .. controls (0.15674,0.90000) and (0.19690,1.10000) .. (0.23843,1.30000)
  .. controls (0.30764,1.63333) and (0.38073,1.96667) .. (0.45644,2.30000)
  .. controls (0.58516,2.86667) and (0.72154,3.43333) .. (0.86333,4.00000)
  .. controls (1.03014,4.66667) and (1.20454,5.33333) .. (1.38493,6.00000)
  .. controls (1.65551,7.00000) and (1.93957,8.00000) .. (2.23445,9.00000)
  .. controls (2.62763,10.33333) and (3.04009,11.66667) .. (3.46864,13.00000)
  .. controls (4.00433,14.66667) and (4.56523,16.33333) .. (5.14800,18.00000)
  .. controls (5.96389,20.33333) and (6.82266,22.66667) .. (7.71942,25.00000)
  .. controls (8.87239,28.00000) and (10.08822,31.00000) .. (11.36162,34.00000)
  .. controls (12.77650,37.33333) and (14.26255,40.66667) .. (15.81632,44.00000)
  .. controls (17.37009,47.33333) and (18.99166,50.66667) .. (20.67974,54.00000)
  .. controls (22.19901,57.00000) and (23.77219,60.00000) .. (25.39930,63.00000)
  .. controls (26.84562,65.66667) and (28.33455,68.33333) .. (29.86658,71.00000)
  .. controls (30.82409,72.66667) and (31.79844,74.33333) .. (32.78981,76.00000)}
\newcommand{\FBNormals}{%
\begin{tikzpicture}[x=1pt,y=1pt,fbpanel,every node/.style={inner sep=1.1pt}]
\path[use as bounding box] (-4,-135) rectangle (457,99);
\node at (104,90) {\textbf{(a)}\enspace Points on the free boundary};
\node at (346,90) {\textbf{(b)}\enspace Inward unit normals};
\begin{scope}[xshift=81pt]
  \begin{scope}
    \clip (23,0) circle (70pt);
    \FBBackground
    \fill[FBpos] \FBLogNormals -- (100,76) -- (100,-76) -- cycle;
    \draw[fbtangent] (0,-80)--(0,80);
    \draw[fbcurve] \FBLogNormals;
  \end{scope}
  \draw[FBouter,line width=.72pt] (23,0) circle (70pt);
  \node[text=FBnorm] at (74,0) {$\Omega$};
  \draw[fbvector] (0,0)--(43,0);
  \node[left,fill=white] at (-3,0) {$0$};
  \fill[FBink] (0,0) circle (1.55pt);
  \coordinate (Pplus) at (22.89455,-58.30049);
  \coordinate (Pminus) at (22.89455,58.30049);
  \draw[fbvector] (Pplus)--(60.98860,-38.35449);
  \draw[fbvector] (Pminus)--(60.98860,38.35449);
  \fill[FBink] (Pplus) circle (1.7pt) (Pminus) circle (1.7pt);
  \node[left,fill=white] at (17.89455,-59.30049) {$P_+$};
  \node[left,fill=white] at (17.89455,59.30049) {$P_-$};
\end{scope}
\begin{scope}[xshift=269pt]
  \coordinate (Np) at (111.62444,58.44642);
  \coordinate (Nm) at (111.62444,-58.44642);
  \coordinate (Nzero) at (126,0);
  \draw[FBouter,line width=.43pt] (103.21316,-72.27063) arc (-35:35:126pt);
  \node[FBaxis] at (91,71) {$S^1$};
  \draw[FBnorm,line width=.94pt] (0,0)--(Np) (0,0)--(Nm) (0,0)--(Nzero);
  \draw[fbvector] (0,0)--(80.61765,42.21130);
  \draw[fbvector] (0,0)--(80.61765,-42.21130);
  \draw[fbvector] (0,0)--(91,0);
  \draw[FBlong,line width=1.28pt] (Np)--(Nm);
  \draw[FBshort,line width=1.35pt,dash pattern=on 3.1pt off 1.45pt] (Np)--(Nzero);
  \node[FBlong] at (100,-26) {$d_2$};
  \node[FBshort] at (132,27) {$d_0$};
  \node[left] at (-4,0) {$0$};
  \fill[FBink] (0,0) circle (1.55pt) (Np) circle (1.7pt) (Nm) circle (1.7pt) (Nzero) circle (1.7pt);
  \node[right] at (120,59) {$\nu(P_+)$};
  \node[right] at (120,-59) {$\nu(P_-)$};
  \node[right] at (131,0) {$\nu(0)$};
\end{scope}
\begin{scope}[font=\fontsize{11}{13}\selectfont]
\node at (104,-91) {$\textcolor{FBshort}{d_0}=|\nu(P_+)-\nu(0)|$};
\node at (346,-91) {$\textcolor{FBlong}{d_2}=|\nu(P_+)-\nu(P_-)|$};
\node at (104,-116) {$\displaystyle \textcolor{FBshort}{d_0}\log\frac{1}{|P_+|}\longrightarrow\frac{\pi}{2}$};
\node at (346,-116) {$\displaystyle \textcolor{FBlong}{d_2}\log\frac{1}{|P_+-P_-|}\longrightarrow\pi$};
\end{scope}
\end{tikzpicture}%
}

\title{\fontsize{16}{19}\selectfont Local classification and sharp regularity of free boundaries with linear forcing in dimension two}
\author{Jiangwen Wang and Yunwen Yin}
\date{}
\hypersetup{pdfauthor={Jiangwen Wang and Yunwen Yin},pdftitle={Local classification and sharp regularity of free boundaries with linear forcing in dimension two}}
\begin{document}
\setlength{\baselineskip}{17pt}
\maketitle
\markboth{Jiangwen Wang and Yunwen Yin}{Local classification and free Boundaries with Linear Forcing in Dimension Two}
{\renewcommand{\thefootnote}{}\footnote{School of Mathematics of Southeast University, Southeast University, Nanjing 211189, P.R. China.\\E-mail:~\href{mailto:jiangwen_wang@seu.edu.cn}{jiangwen\_wang@seu.edu.cn}, \href{mailto:yunwenyin@seu.edu.cn}{yunwenyin@seu.edu.cn}.}}
\begin{abstract}
In this paper, we resolve the three questions posed by Salo and Shahgholian [A free boundary approach to non-scattering obstacles with vanishing contrast, \emph{Arch. Ration. Mech. Anal.}, to appear] concerning the free boundary problem $\Delta u=x_1\chi_D$ with $u=0$ outside $\overline D$ in dimension two.
We first give a complete local classification of Lipschitz free boundaries and deduce that $\partial D$ is $C^1$ near every point of $\partial D\cap\{x_1=0\}$.
We then use this regularity to prove that the cubic blowup is unique there.
If, in addition, the right-hand side changes sign in every neighborhood of such a point, the free boundary is locally $C^{1,1}$.
Without this assumption, however, the unit normal may have only a logarithmic modulus of continuity.
To quantify this loss of regularity, we derive precise asymptotic expansions for the free boundary and determine the exact leading constants in the pointwise and uniform moduli of continuity of the unit normal.
Finally, we prove that both regularity estimates are optimal by constructing two solutions with the same cubic blowup.
\PDEkeywords{Free boundary; obstacle problem; sign-changing source; uniqueness of blowups; conformal mapping.}
\end{abstract}


\medskip
\section{Introduction}\label{sec:intro}

Let $D\subset\R^2$ be a Lipschitz domain with $0\in\partial D$, and suppose that $u\in C^{1,1}_{\mathrm{loc}}(B_2)$ solves
\begin{equation}\label{eq:main}
 \Delta u=x_1\chi_D\quad\text{in }B_2,\qquad
 u|_{B_2\setminus\overline D}=0 .
\end{equation}
Here $B_r=B_r(0)$, and the equation is understood in the sense of distributions.
We study the regularity of the free boundary $\partial D$ near $0$, together with the behavior of $u$ as this point is approached from $D$.
The homogeneity of the linear factor $x_1$ leads naturally to the cubic rescalings
\begin{equation}\label{eq:scaling}
 u_r(X)=\frac{u(rX)}{r^3},\qquad X\in B_{\frac{2}{r}},\quad r>0 .
\end{equation}
Indeed, $u_r$ satisfies the same equation with $D$ replaced by $\{X:rX\in D\}$.

\begin{samepage}
In their work on non-scattering obstacles, Salo and Shahgholian \cite[Section 1.4]{SS} posed three questions concerning \eqref{eq:main}.
\begin{itemize}
\item[\textbf{Q1.}] {\it Determine whether $u_r$ has a unique limit as $r\downarrow0$.}
\item[\textbf{Q2.}] {\it Determine whether $\partial D$ is of class $C^1$ in a neighborhood of $0$.}
\item[\textbf{Q3.}] {\it Assuming that $\partial D$ is $C^1$, determine whether it is necessarily $C^{1,\alpha}$ for some $\alpha>0$, smooth, or even real analytic near $0$.}
\end{itemize}
\end{samepage}

For the model \eqref{eq:main}, we answer all three questions.
The answers to the first two are affirmative, whereas the answer to the third depends on how $D$ meets the line $\{x_1=0\}$.
If $D$ meets both sides arbitrarily close to $0$, the free boundary is $C^{1,1}$, and this regularity is optimal.
If $D$ lies on one side near $0$, the unit normal may have only a logarithmic modulus of continuity.
Both behaviors can occur for solutions with the same tangent line at $0$ and the same blowup.

\subsection{Background}
The questions above originate in inverse boundary problems and inverse scattering with a single measurement \cite{SS21,SS}.
In both settings, the aim is to recover an inclusion or, at least, to distinguish it from the homogeneous background.
The free boundary formulation becomes particularly delicate when the incident field vanishes at the boundary point under consideration.

For a bounded smooth domain $\Omega\subset\R^n$, $n\ge2$, consider the Dirichlet problem
\begin{equation*}
 (\Delta+q)v=0\quad\text{in }\Omega,\qquad v|_{\partial\Omega}=g .
\end{equation*}
Here $q\in L^\infty(\Omega)$, and we assume that the Dirichlet problem is uniquely solvable.
Given one nonzero boundary value $g$, we measure the corresponding normal derivative $\partial_\nu v|_{\partial\Omega}$.
For $q=h\chi_D$ with an open set $D$ satisfying $\overline D\subset\Omega$, the central issue is whether this measurement can coincide with that for $q=0$.
This is a single-measurement counterpart of Calder\'on's conductivity problem \cite{Cal}.
The classical uniqueness results \cite{AP,SU} use the full Dirichlet-to-Neumann map, while a single measurement can still provide size estimates for a conductivity inclusion \cite{Ale}.
Free boundary regularity enters the uniqueness argument of Alessandrini and Isakov \cite{AI} and was further developed by Athanasopoulos, Caffarelli, and Salsa \cite{ACS}.

In inverse scattering, let $D\subset\R^n$ be a bounded open set and $q=h\chi_D$ with $h\in L^\infty(D)$.
At a fixed frequency $k>0$, the incident wave $v_0\not\equiv0$ and the total field $v$ satisfy
\begin{equation*}
 (\Delta+k^2)v_0=0,\qquad (\Delta+k^2+q)v=0\quad\text{in }\R^n,
\end{equation*}
where $v-v_0$ is outgoing.
If its far-field pattern vanishes identically, then $D$ is said to be non-scattering for the given contrast and incident wave \cite{CK,SS21}.
When $\R^n\setminus\overline D$ is connected, Rellich's lemma and unique continuation imply that $v=v_0$ in $\R^n\setminus\overline D$.
For a Lipschitz domain $D$, the restrictions of $v$ and $v_0$ to $D$ therefore solve an interior transmission problem \cite{CPS}, with the additional requirement that $v_0$ extend to a solution in all of $\R^n$.
Setting $w=v-v_0$ gives
\begin{equation*}
 (\Delta+k^2+q)w=-hv_0\chi_D\quad\text{in }\R^n,\qquad
 w=0\quad\text{in }\R^n\setminus\overline D .
\end{equation*}
In the bounded-domain problem, let $v_0$ be the harmonic function with boundary value $g$.
If the two measurements agree and $\Omega\setminus\overline D$ is connected, unique continuation from $\partial\Omega$ yields the same problem in $\Omega$ with $k=0$.
Elliptic regularity shows that $w$ is locally $C^{1,\beta}$ for every $0<\beta<1$.
Consequently, both $w$ and $\nabla w$ vanish on any Lipschitz portion of $\partial D$.
Both inverse problems therefore lead to a free boundary problem.

Regularity of the boundary plays a central role in scattering and non-scattering phenomena.
Bl{\aa}sten, P\"aiv\"arinta, and Sylvester \cite{BPS} proved that a rectangular box with a smooth contrast that is nonzero at a vertex scatters every nontrivial incident wave, combining complex geometrical optics solutions with Laplace transforms of harmonic polynomials.
In dimension two, P\"aiv\"arinta, Salo, and Vesalainen \cite{PSV} treated strictly convex corners for contrasts supported in a sector, allowing the incident wave to vanish at the corner.
For analytic and piecewise analytic inhomogeneities with constant refractive index in dimension two, see also Hovsepyan and Vogelius \cite{HV}.
Conversely, non-scattering configurations can be constructed under suitable geometric conditions.
If $\partial D$ is real analytic and $v_0$ is positive on $\partial D$, Salo and Shahgholian \cite[Theorem 2.1]{SS21} showed that one can choose $h$ so that $v=v_0$ outside $D$.
Moreover, $h$ may be prescribed as an arbitrary real analytic function near $\partial D$.
For a bounded Lipschitz domain with connected exterior, Kow, Salo, and Shahgholian \cite{KSSpos} constructed a Herglotz wave positive on $\partial D$ whenever $k^2>0$ is not a Dirichlet eigenvalue of $-\Delta$ in $D$.
Quadrature-domain methods yield non-scattering domains with inward cusps at any positive frequency \cite{KLSS}; a variational construction of hybrid quadrature domains and its scattering applications is given in \cite{KSSmin}.

The free boundary approach applies directly to Lipschitz graphs, without requiring a piecewise smooth boundary.
Suppose first that $h$ is H\"older continuous up to $p\in\partial D$ and that $h(p)v_0(p)\ne0$.
Since $w(p)=0$, multiplying $w$ by a constant and taking real parts leads locally to
\begin{equation*}
 \Delta u=f\chi_D,\qquad u=0\quad\text{outside }\overline D,\qquad f(p)=1 .
\end{equation*}
Here $f$ is positive near $p$, whereas $u$ may change sign; this is the no-sign obstacle problem.
For the classical obstacle problem, in which $u\ge0$, Caffarelli \cite{Caf77,Caf98} established free boundary regularity near points where the coincidence set has positive density.
In dimension two, Caffarelli and Rivi\`ere \cite{CR} used conformal mappings to study the analyticity of regular arcs.
Without a sign condition on $u$, Caffarelli, Karp, and Shahgholian \cite{CKS} proved local analyticity for $f=1$ under a thickness assumption on the zero set.
For the general theory, see \cite{PSU}.

For variable $f$, regularity of the solution must be distinguished from regularity of the free boundary.
In the no-sign problem $\Delta u=f\chi_{\{u\ne0\}}$, Andersson, Lindgren, and Shahgholian \cite[Theorem 1]{ALS} established a $C^{1,1}$ estimate for $u$ when $f$ is the Laplacian of a $C^{1,1}$ function.
In \eqref{eq:main}, we have $x_1=\Delta\big(\frac{x_1^3}{6}\big)$ and $\chi_D=\chi_{\{u\ne0\}}$ almost everywhere in $B_2$, because $u$ is real analytic in $D\cap B_2$ and cannot vanish on any open subset there.
Their $C^1$ free boundary result \cite[Theorem 2]{ALS}, however, requires a thickness condition, Dini continuity of $f$, and, crucially, $f\ne0$ at the point under consideration.
Likewise, Salo and Shahgholian \cite[Theorems 1.4 and 1.5]{SS21} established a local alternative between $C^1$ regularity and thinness of the complement when $h$ is Dini continuous and $h(p)v_0(p)\ne0$.
The exterior cone condition for a Lipschitz domain excludes the second alternative.
Under suitable analyticity assumptions on the refractive index, Cakoni and Vogelius \cite{CV} then proved that a Lipschitz interface is real analytic near $p$ in dimensions two and three.
The nonvanishing condition also enters the passage from $C^1$ to analytic free boundaries through the method of Kinderlehrer and Nirenberg \cite{KN}.
Related transmission problems with a changing principal part lead instead to Bernoulli free boundary problems, including nondegenerate and degenerate cases in anisotropic media \cite{KSSan,KSSdeg} and corner and edge problems in elastic scattering \cite{KSSel}.

We now return to the Laplacian as principal part and take $v_0$ real-valued.
The common nonvanishing assumption above excludes the remaining degenerate situation $h(p)\ne0$ but $v_0(p)=0$.
If $v_0$ vanishes on a whole neighborhood of $p$ in $\partial D$ and $\nabla v_0(p)\ne0$, the boundary is locally contained in a regular nodal hypersurface; see also \cite[Theorem 1.6]{SS21}.
The difficulty already arises when $p$ is an isolated zero of the restriction of $v_0$ to $\partial D$.

Take $p=0$ and suppose that $v_0$ has a zero of order $m\ge1$ at $0$.
Comparing terms of lowest degree in the Helmholtz equation shows that its first nonzero homogeneous Taylor polynomial $H_m$ is harmonic.
If $h$ is $C^\alpha$ up to $0$ for some $0<\alpha<1$, then in $D$ we have
\begin{equation*}
 -h(x)v_0(x)=-h(0)H_m(x)+O(|x|^{m+\alpha}) .
\end{equation*}
At a simple zero, $H_1(x)=\nabla v_0(0)\cdot x$.
After a rotation and multiplication by a nonzero constant, the leading term in the source becomes $x_1$.
In dimension two, retaining only this term and the principal part of the operator yields \eqref{eq:main}.
We focus on this exact model, which already exhibits the degeneracy left open by the nonvanishing theory.

The harmonicity of $H_m$ is crucial for excluding corners \cite{SS}.
Indeed, for the first quadrant $D$, the function $u=(x_1)_+^2(x_2)_+^2$ satisfies $\Delta u=2|x|^2\chi_D$ and vanishes outside $D$; here the leading polynomial $2|x|^2$ is not harmonic \cite[Section 1.2]{SS}.
More generally, consider $\Delta u=f\chi_D$ with zero exterior values, where $D$ is Lipschitz and $f\in C^\alpha$ has the form $H_m+O(|x|^{m+\alpha})$.
Salo and Shahgholian established growth estimates of order $m+2$ and used a variant of Weiss's monotonicity formula \cite{Weiss} to show that every blowup is homogeneous of degree $m+2$.
In dimension two, if $H_m$ is harmonic, the support of every blowup is a closed half-plane \cite[Theorems 1.7 and 1.8]{SS}.

If $\partial D$ has two one-sided tangent rays at $0$, the dilates of $D$ approach a sector, and every blowup vanishes outside the closed sector and has Laplacian $H_m$ in its interior.
Since $H_m$ cannot vanish on an open set, the support of the blowup is the entire closed sector, whose opening angle must therefore be $\pi$.
This excludes a corner.
For \eqref{eq:main}, Salo and Shahgholian \cite[Theorem 1.9]{SS} established $C^1$ regularity near $0$ when $\partial D$ is piecewise $C^1$ or $D$ is convex.
Their two-dimensional scattering result \cite[Theorem 1.2]{SS} applies to bounded obstacles that are convex or simply connected with piecewise $C^1$ boundary.
If the boundary fails to be $C^1$ near a point where $h$ is H\"older continuous and nonzero, every nontrivial incident wave scatters, including waves that vanish at that point.

For a general Lipschitz graph, however, the existence of one-sided tangents is not known a priori.
The half-plane classification does not determine whether the limiting normal depends on the sequence of scales used in the blowup.
Moreover, even after a tangent at $0$ has been identified, continuity of the normal in a full neighborhood of $0$ remains to be proved.
These are precisely the issues addressed by \textbf{Q1} and \textbf{Q2} for the exact model \eqref{eq:main}.
The general problem of passing from a classification of global solutions to local regularity is discussed in \cite[Section 5]{KSS}.

For \textbf{Q3}, Yeressian \cite{Yer} studied a related problem with the same cubic scaling.
For nonnegative solutions of $\Delta v=|x_1|\chi_{\{v>0\}}$ in dimension two, he proved uniqueness of blowups on $\{x_1=0\}$.
Under additional monotonicity and convexity assumptions, a one-sided free boundary graph tangent to this line is either flat or fails to be $C^{1,\alpha}$ for every $\alpha>0$; see \cite[Theorems 7 and 10]{Yer}.
In \eqref{eq:main}, by contrast, the right-hand side may change sign in every neighborhood of $0$.
It is therefore essential to distinguish this situation from the case in which $D$ remains on one side of $\{x_1=0\}$, even when both have the same limiting half-plane.

\subsection{Main results}
Our first result establishes both uniqueness of the cubic blowup and $C^1$ regularity of the free boundary.
We write $s_+=\max(s,0)$.

\begin{theorem}\label{thm:main}
Let $D$ and $u$ be as in \eqref{eq:main}.
Then $\partial D$ is $C^1$ in a neighborhood of $0$.
If $\nu$ denotes the interior unit normal to $\partial D$ at $0$, then
\begin{equation}\label{eq:profile}
 u_r(X)\longrightarrow v_\nu(X)
 =(X\cdot\nu)_+^2\left(\frac{X_1}{2}-\frac{\nu_1}{3}X\cdot\nu\right)
 \quad\text{in } C^1_{\mathrm{loc}}(\R^2)
\end{equation}
as $r\downarrow0$.
\end{theorem}

Although the polynomial $x_1$ changes sign in every ball about $0$, the truncated source $x_1\chi_D$ need not do so.
The required sign-changing condition is
\begin{equation}\label{eq:sign}
 D\cap B_r\cap\{x_1>0\}\ne\emptyset,\qquad
 D\cap B_r\cap\{x_1<0\}\ne\emptyset
 \quad\text{for all }0<r<1 .
\end{equation}
Equivalently, the origin belongs to the closures of both the positive and negative sets of the right-hand side in \eqref{eq:main}.
Since $D$ is open, both sets then have positive area in every ball about $0$, although no lower bound is imposed on the proportion of the ball occupied by either set.

\begin{theorem}\label{thm:sharp}
Suppose that $D$ and $u$ satisfy the assumptions of Theorem~\ref{thm:main}.
\begin{enumerate}
\item If \eqref{eq:sign} holds, then $\partial D$ is $C^{1,1}$ near $0$.
There are solutions satisfying \eqref{eq:sign} for which $\partial D$ is not twice differentiable at $0$.
\item If the tangent line to $\partial D$ at $0$ is different from $\{x_1=0\}$, then $\partial D$ is real analytic near $0$.
\item In general there are solutions for which $\partial D$ is not $C^{1,\alpha}$ near $0$ for any $\alpha>0$.
This can occur even if $x_1\chi_D$ takes both signs in $B_2$.
\end{enumerate}
\end{theorem}

The first two assertions are connected through a density condition.
If the positive and negative sets of $x_1\chi_D$ both have positive upper area density at $0$, then the tangent line is necessarily different from $\{x_1=0\}$; see Corollary~\ref{cor:density}.
By contrast, in the sharp example for the first assertion, one of these sets meets every $B_r$ but has area at most $Cr^3$ there.

Our final theorem describes how the two arcs of $\partial D$ meet at $0$.
We write $x=x_1$, $y=x_2$, and $z=x+iy$ in the original coordinates.
The integer $m$ in the second alternative quantifies the contact between the graph and the line $\{x=0\}$.

\begin{theorem}\label{thm:classification}
Under the assumptions of Theorem~\ref{thm:main}, exactly one of the following alternatives holds near $0$.
\begin{enumerate}
\item The boundary is a regular real analytic arc.
\item The boundary is a graph $x=g(y)$ with $g(0)=g'(0)=0$.
For some integer $m\ge2$ one has $g\in C^{m-1,1}$, and $g^{(m)}$ has finite nonzero one-sided limits at $0$ which are negatives of each other.
In particular, $g$ is not $C^m$ at $0$.
\item The boundary is a $C^1$ graph $x=g(y)$ with $g(0)=g'(0)=0$.
There is a sign $\sigma\in\{-1,1\}$ such that $D$ is locally contained in $\{\sigma x>0\}$ and
\begin{equation}\label{eq:asymptotic}
 \lim_{y\to0}\frac{g(y)\log\frac{1}{|y|}}{|y|}=\sigma\frac{\pi}{2},\qquad
 \lim_{y\to0^\pm}g'(y)\log\frac{1}{|y|}=\pm\sigma\frac{\pi}{2}.
\end{equation}
\end{enumerate}
In all three cases, the boundary is real analytic away from $0$ in a sufficiently small neighborhood.
Moreover, every alternative occurs, including every integer $m\ge2$ in the second one.
\end{theorem}

\begin{remark}\label{rem:contact}
The half-plane solutions $\frac{(x_1)_+^3}{6}$ and $\frac{x_1(x_2)_+^2}{2}$ illustrate the first alternative of Theorem~\ref{thm:classification}.
In the first example the free boundary coincides with the line $\{x=0\}$, and in the second it meets this line transversally.
In the other two alternatives, the free boundary meets the line $\{x=0\}$ tangentially, and the origin is the only contact point in a sufficiently small neighborhood.
\end{remark}

\begin{remark}\label{rem:continuation}
In the second alternative of Theorem~\ref{thm:classification}, the jump in $g^{(m)}$ prevents the two arcs from forming a single analytic graph.
In the examples \eqref{eq:medge}, neither arc extends real analytically through $0$.
Indeed, for $t>0$ we have $x=t^m$ and $y=t+\frac{2}{\pi}t^m\log t$.
Since $\frac{y}{t}\to1$, factoring $t^m-y^m$ gives
\begin{equation*}
 \lim_{y\downarrow0}\frac{g(y)-y^m}{y^{2m-1}\log y}=-\frac{2m}{\pi}.
\end{equation*}
For $t<0$ the same computation with $g(y)+y^m$ and $\log|y|$ gives the limit $\frac{2m}{\pi}$ as $y\uparrow0$.
Neither asymptotic behavior is compatible with a convergent Taylor series at $0$, because such a series cannot produce a nonzero logarithmic term of finite polynomial order.
\end{remark}

\begin{remark}\label{rem:normal}
In the third alternative of Theorem~\ref{thm:classification}, let $\nu$ be the interior unit normal on a sufficiently small arc $\Gamma$ about $0$.
The pointwise modulus at $0$ and the uniform modulus on $\Gamma$ have different leading constants.
By Corollary~\ref{cor:modulus},
\begin{equation*}
 \begin{aligned}
 \lim_{h\downarrow0}\left(\log\frac{1}{h}\right)
 \sup_{\substack{P\in\Gamma\\ |P|\le h}}|\nu(P)-\nu(0)|&=\frac{\pi}{2},\\
 \lim_{h\downarrow0}\left(\log\frac{1}{h}\right)
 \sup_{\substack{P,Q\in\Gamma\\ |P-Q|\le h}}|\nu(P)-\nu(Q)|&=\pi .
 \end{aligned}
\end{equation*}
The larger constant comes from pairs of points lying on opposite sides of $0$ along the arc.
\end{remark}

\subsection{Ideas of the proofs}
The existing classification of blowups leaves the direction of the limiting half-plane undetermined.
For every unit vector $\nu$, the function $v_\nu$ in \eqref{eq:profile} solves the equation in the whole plane with $D=\{X\cdot\nu>0\}$, and all these solutions have the same Weiss energy.
Indeed, by \cite[Lemma 3.4]{SS},
\begin{equation*}
 \int_{B_1} \big(|\nabla v_\nu|^2+2X_1v_\nu\big)\,dX
 -3\int_{\partial B_1}v_\nu^2\,dS
 =\int_{B_1}X_1v_\nu\,dX=\frac{\pi}{96}.
\end{equation*}
Consequently, energy considerations alone do not select a direction.
To prove Theorem~\ref{thm:main}, we first recover the tangent line directly from the equation in the original domain.

Since $u-\frac{x^3}{6}$ is harmonic in $D\cap B_2$, its complex gradient, multiplied by $-2$, defines a holomorphic function $F$.
The exterior condition yields $\nabla u=0$ on the free boundary and hence
\begin{equation}\label{eq:squareboundary}
 F(z)=x^2=\frac{1}{4}(z+\bar z)^2\quad\text{on }\partial D .
\end{equation}
\begingroup
\linespread{1.04}\selectfont
Here and below, all boundary identities are understood locally near $0$.
A holomorphic square root $G$ of $F$ with boundary values $x$ would yield a Schwarz function $2G-z$ for the arc, as in Sakai~\cite{Sakai}.
Vardakis and Volberg \cite[Theorem 5.1]{VV} studied the more general relation $F(z)=\Phi(z,\bar z)$ and established regularity away from an exceptional set, with possible cusps.
In the present setting, however, the two roots of \eqref{eq:squareboundary} for $\bar z$ coincide precisely at the point of interest.

In dimension two, De Philippis, Spolaor, and Velichkov \cite{DSV} developed a conformal hodograph transform for branch points in Bernoulli free boundary problems.
Their approach uses reflection and the order of vanishing of a holomorphic extension to determine the local behavior of the free boundary.
A related observation plays a role in our analysis, but here the boundary values become nonnegative only after the conformal change of variables.
This allows us to take a holomorphic square root after reflection, although the signs of its boundary values relative to the first coordinate of the conformal map may differ on the two sides of the origin.
When these signs differ, a logarithmic term appears in the conformal representation of the free boundary.

Let $\phi$ map an upper half-disk conformally onto a Jordan subdomain of $D$ that agrees with $D$ near $0$, normalized by $\phi(0)=0$.
Since $F\circ\phi$ has nonnegative boundary values on the diameter near $0$, Schwarz reflection extends it to a disk about $0$.
Unless it vanishes identically, its zero at $0$ has even order, so we may write $F\circ\phi=A^2$, where $A$ is holomorphic and real on the diameter.
The quotient $\frac{\operatorname{Re}\phi(t)}{A(t)}$ is constant on each side of $0$ and takes values in $\{1,-1\}$, although the two signs need not agree.

We choose the sign of $A$ so that the quotient equals $1$ for $t>0$.
The real part of $1+\frac{2i}{\pi}\operatorname{Log}w$ takes the values $1$ and $-1$ on the positive and negative half-axes, respectively, when approached from above.
Subtracting a function with the prescribed real part and applying Schwarz reflection a second time gives
\begin{equation*}
 \phi(w)=A(w)\left(1+\varepsilon\frac{2i}{\pi}\operatorname{Log}w\right)+iB(w),
 \qquad \varepsilon\in\{0,1\},
\end{equation*}
where $B$ is likewise holomorphic across the diameter and real there.
This argument requires only continuity of the boundary correspondence.

If both $A$ and $B$ vanished to order at least two, the limiting directions of the images of rays would cover the unit circle with at most one point removed, contradicting the exterior cone condition.
Thus, either $A'(0)$ or $B'(0)$ is nonzero.
When $\varepsilon=0$, this yields a regular analytic parametrization.
When $\varepsilon=1$, the imaginary part of $\phi(t)$ is strictly monotone near $0$: for a simple zero of $A$ this follows from the logarithmic term, while for a higher-order zero it follows from $B'(0)\ne0$.
The boundary is therefore a $C^1$ graph over the imaginary axis, even if $\phi'$ is unbounded.
In the exceptional case $F\circ\phi\equiv0$, the boundary is simply a segment of this axis.
This establishes the regularity assertion in Theorem~\ref{thm:main}.
The rescaled domains therefore have a unique limiting half-plane.
Cubic growth estimates provide compactness, and any two limits of \eqref{eq:scaling} differ by a harmonic function in $\R^2$ that vanishes on the exterior half-plane.
Unique continuation then yields uniqueness of the blowup.

To prove Theorem~\ref{thm:classification}, it remains to analyze the graph when $\varepsilon=1$.
On the diameter, we have
\begin{equation*}
 x(t)=\operatorname{sgn}(t)A(t),\qquad
 y(t)=B(t)+\frac{2}{\pi}A(t)\log|t|.
\end{equation*}
Both tangential alternatives arise here, so a tangent line different from $\{x=0\}$ forces the real analytic alternative and proves the analyticity assertion in Theorem~\ref{thm:sharp}.
If $A$ has a simple zero, the logarithmic term dominates $y(t)$.
The coefficient $A'(0)$ cancels in the quotient of the derivatives of the two coordinates, producing the universal constants in \eqref{eq:asymptotic}.
If $A$ has a zero of order $m\ge2$, then $y'(0)=B'(0)\ne0$.
When differentiating $x(t)=g(y(t))$, the only term involving the potentially unbounded derivative $y^{(m)}$ is multiplied by $g'(y(t))=O(|t|^{m-1})$ and therefore tends to zero.
The jump in $x^{(m)}$ consequently produces the jump in $g^{(m)}$.

The proof of Theorem~\ref{thm:sharp} also uses the position of $D$ relative to the graph.
In the simple-zero case with $\varepsilon=1$, the boundary lies on one side of $\{x=0\}$.
Evaluating $\phi$ on the positive imaginary axis shows that the interior lies on the same side.
Thus, \eqref{eq:sign} excludes the only case in which the unit normal can fail to be Lipschitz.
To establish sharpness, we reverse the construction.
We prescribe $A$ and $B$ so that $\phi$ is injective with bounded inverse derivative, and then integrate the identity $F\circ\phi=A^2$ to recover $u$.
The boundary identity forces the gradient to vanish on the arc; choosing the integration constant appropriately makes the function vanish there as well, allowing extension by zero.

With $\varepsilon=1$, the choice $A(w)=w$ and $B=0$ produces the logarithmic graph.
The choices $A(w)=w^m$ and $B(w)=w$ realize the higher-order alternative for every $m\ge2$; for $m=2$, the second derivative jumps and the source changes sign at every scale.
The separate choice $A(w)=w(1-4w)$ and $B(w)=-60w$ gives a logarithmic graph for which the source takes both signs in $B_2$, although \eqref{eq:sign} fails.
For comparison, reflect the example with $m=2$ by replacing $u(x,y)$ with $-u(-x,y)$ and reflecting $D$; this preserves \eqref{eq:main}.
After this reflection, that graph and the logarithmic graph have inward normal $e_1$ and the same blowup $\frac{(X_1)_+^3}{6}$.
The portion of the reflected domain on which $x<0$ has zero density at $0$ and disappears in the limiting half-plane.
Thus, the blowup alone cannot determine the optimal regularity.
Figure~\ref{fig:fb-profiles} illustrates this distinction.   
\par\endgroup\nopagebreak[4]
\begin{figure}[H]
\centering
\scalebox{0.9}{\FBProfiles}
\caption{Three solutions with the same cubic blowup $\frac{(X_1)_+^3}{6}$. In the reflected example (b), the negative set of the source meets every neighborhood of the origin but has zero density there.}
\label{fig:fb-profiles}
\end{figure}

\medskip
\noindent\textbf{Organization of the article.}
\enlargethispage{\baselineskip}
We derive a conformal representation in Section~\ref{sec:representation} and use it in Section~\ref{sec:regularity} to classify the free boundary and determine its regularity.
In Section~\ref{sec:blowup}, we deduce uniqueness of the cubic blowup, completing the proof of Theorem~\ref{thm:main}.
Finally, the examples in Section~\ref{sec:examples} establish sharpness and complete the proofs of Theorems~\ref{thm:sharp} and~\ref{thm:classification}.

\section{A representation of the free boundary}\label{sec:representation}

In this section, we use Schwarz reflection twice to derive the conformal representation in Proposition~\ref{prop:reflection}.
The first reflection extends $F\circ\phi$, whose nonnegative boundary values allow us to take a holomorphic square root $A$.
After accounting for a possible change of sign in $\operatorname{Re}\phi=\pm A$ by a logarithmic term, we extend the remainder by a second reflection.

We use the notation
\begin{equation*}
 U_\rho=\{w\in\mathbb C: |w|<\rho,\ \operatorname{Im}w>0\},\qquad
 I_\rho=(-\rho,\rho),\qquad a=\frac{2}{\pi} .
\end{equation*}
We fix the branch $\operatorname{Log}w=\log|w|+i\arg w$ with $0<\arg w<\pi$.
Boundary values on the punctured real axis are always taken from above.

\subsection{The holomorphic function}
We may assume that $u$ is real-valued.
Indeed, the imaginary part of a complex-valued solution is harmonic in $B_2$ and vanishes on a nonempty open subset, so it must vanish identically.
Since every point of the Lipschitz boundary in $B_2$ can be approached from the exterior of $\overline D$, continuity yields
\begin{equation}\label{eq:cauchy}
 u=0,\qquad \nabla u=0\qquad\text{on }\partial D\cap B_2 .
\end{equation}
Define
\begin{equation}\label{eq:F}
 F(z)=x^2-2(u_x-iu_y),\qquad z=x+iy\in D\cap B_2 .
\end{equation}
The function $u-\frac{x^3}{6}$ is harmonic in $D\cap B_2$, and hence $F$ is holomorphic there.
Indeed, writing $\partial_{\bar z}=\frac{1}{2}(\partial_x+i\partial_y)$, we have
\begin{equation*}
 \partial_{\bar z}F=x-(u_{xx}+u_{yy})=0 .
\end{equation*}
Moreover, $F$ extends continuously to the boundary arc and satisfies \eqref{eq:squareboundary} by \eqref{eq:cauchy}.

We next choose a Jordan domain $\Omega\subset D\cap B_2$ that agrees with $D$ near $0$.
For this purpose only, we use coordinates $(\xi,\eta)$ in which $D$ is locally given by $\eta>f(\xi)$, with $f$ Lipschitz and $f(0)=0$.
We may take
\begin{equation*}
 \Omega=\{(\xi,\eta):|\xi|<\delta,\ f(\xi)<\eta<h\},
\end{equation*}
where $h>0$ is small and $\delta>0$ is chosen so that $|f|<\frac{h}{2}$ on $[-\delta,\delta]$ and the closed rectangle lies in the coordinate neighborhood in $B_2$.
We then return to the original coordinates, so that the source in $D$ remains $x$.

By the Riemann mapping theorem and Carath\'eodory's theorem for Jordan domains (see \cite[Chapter 2]{Pom}), there exists a conformal map
\begin{equation*}
 \phi:U_1\longrightarrow\Omega
\end{equation*}
that extends to a homeomorphism of the closures and satisfies $\phi(0)=0$.
The latter normalization can be achieved by composing with a disk automorphism that preserves the upper half-disk.
For $\rho>0$ sufficiently small, $\phi(I_\rho)$ is an open arc of $\partial D$ containing $0$.
At this stage, we use only the continuity and injectivity of the boundary correspondence.

\subsection{Two applications of reflection}
\begin{proposition}\label{prop:reflection}
Either $\partial D$ agrees with the line $\{x=0\}$ near $0$, or, after decreasing $\rho$, there exist functions $A,B$, holomorphic in $\{|w|<\rho\}$ and real-valued on $I_\rho$, and a number $\varepsilon\in\{0,1\}$ such that
\begin{equation}\label{eq:rep}
 F(\phi(w))=A(w)^2,\qquad
 \phi(w)=A(w)(1+i\varepsilon a\operatorname{Log}w)+iB(w)
 \qquad (w\in U_\rho).
\end{equation}
Here $A(0)=B(0)=0$ and $A$ has no other zero in the disk.
\end{proposition}

\begin{proof}
The function $G=F\circ\phi$ is holomorphic in $U_\rho$ and continuous on $U_\rho\cup I_\rho$.
By \eqref{eq:squareboundary} it satisfies
\begin{equation}\label{eq:Gtrace}
 G(t)=(\operatorname{Re}\phi(t))^2\ge0,\qquad t\in I_\rho .
\end{equation}
By the Schwarz reflection principle, $G$ extends holomorphically to the full disk through $G(w)=\overline{G(\bar w)}$ in the lower half-disk.
If $G$ vanishes identically, then $\operatorname{Re}\phi(t)=0$ on $I_\rho$.
Since the boundary correspondence is a homeomorphism, its image contains an open segment of the imaginary axis about $0$ and therefore represents the entire boundary locally.

Suppose now that $G$ does not vanish identically.
Its Taylor coefficients at $0$ are real, and $G(0)=0$.
Because $G$ is nonnegative on both sides of $0$ on the real axis, its first nonzero Taylor coefficient is positive and its order of vanishing is even.
We may therefore write
\begin{equation*}
 G(w)=w^{2m}h(w),\qquad m\ge1,\quad h(0)>0 .
\end{equation*}
After decreasing $\rho$, we have $\operatorname{Re}h(w)>0$ throughout the disk.
Choosing the square root that is positive on $I_\rho$ yields a holomorphic function $A(w)=w^m\sqrt{h(w)}$ satisfying $A^2=G$.
We remain free to replace $A$ by $-A$.

By \eqref{eq:Gtrace}, the continuous quotient $\frac{\operatorname{Re}\phi(t)}{A(t)}$ takes values in $\{-1,1\}$ for $0<|t|<\rho$ and is constant on each of the two intervals.
We choose the sign of $A$ so that the quotient equals $1$ on $(0,\rho)$, and denote its value on $(-\rho,0)$ by $1-2\varepsilon$.
For $t<0$, we have
\begin{equation*}
 1+i\varepsilon a\operatorname{Log}t
 =1-2\varepsilon+i\varepsilon a\log|t| .
\end{equation*}
For $t>0$, the real part of the expression on the left equals $1$.
Consequently,
\begin{equation*}
 B(w)=\frac{1}{i}\left(\phi(w)-A(w)(1+i\varepsilon a\operatorname{Log}w)\right)
\end{equation*}
has real boundary values on $I_\rho\setminus\{0\}$.
Since $|A(w)\operatorname{Log}w|\le C|w|^m(1+|\log|w||)$, the function $B$ extends continuously to $0$ with $B(0)=0$.
Applying the Schwarz reflection principle to $B$ across the entire interval proves \eqref{eq:rep}.
\end{proof}

\begin{remark}\label{rem:root}
Taking a square root before passing to the parameter plane would require information about the zeros of $F$ in $D$ near $0$.
In the preceding proof, the zeros are considered only after reflection across a straight interval.
In particular, neither reflection requires $\phi$ to be differentiable at $0$.
\end{remark}

\subsection{The leading order of the conformal map}
The Lipschitz assumption provides an exterior cone at $0$, which we use to rule out higher-order vanishing of the conformal map itself.

\begin{lemma}\label{lem:order}
Suppose that \eqref{eq:rep} holds.
Then $|A'(0)|+|B'(0)|>0$.
Moreover, there is $c>0$ such that, after decreasing $\rho$,
\begin{equation}\label{eq:lower}
 |\phi(w)|\ge c|w|,\qquad |\phi'(w)|\ge c\qquad (w\in U_\rho).
\end{equation}
\end{lemma}

\begin{proof}
Write $\phi=P+Q\operatorname{Log}w$, where $P=A+iB$ and $Q=i\varepsilon aA$.
Let $k$ be the smallest positive integer for which at least one of the coefficients $p_k,q_k$ of $w^k$ in $P,Q$ is nonzero.
Such an integer exists because $\phi$ is nonconstant.
Since the Taylor coefficients of $A$ and $B$ are real, it also equals the minimum of their orders.
Here, the order of an identically vanishing function is understood to be infinite.

Fix $0<\theta<\pi$.
If $q_k\ne0$, the leading term of $\phi(re^{i\theta})$ is $q_kr^ke^{ik\theta}\log r$;
if $q_k=0$, it is $p_kr^ke^{ik\theta}$, since $r^{k+1}\log r=o(r^k)$.
Consequently,
\begin{equation*}
 \lim_{r\downarrow0}\frac{\phi(re^{i\theta})}{|\phi(re^{i\theta})|}
 =\zeta e^{ik\theta},\qquad
 \zeta=\begin{cases}
 -\frac{q_k}{|q_k|}&\text{if }q_k\ne0,\\[4pt]
 \frac{p_k}{|p_k|}&\text{if }q_k=0 .
 \end{cases}
\end{equation*}
If $k\ge2$, the set on the right obtained by varying $\theta$ contains the unit circle with at most one point removed.
On the other hand, the exterior cone of $D$ at $0$ excludes an open arc of directions.
Indeed, a ray whose limiting image direction lies in the interior of this arc would be mapped into the exterior cone for all sufficiently small $r$, contradicting $\phi(U_\rho)\subset D$.
Hence $k=1$.

If $q_1=0$, then both $\frac{\phi(w)}{w}$ and $\phi'(w)$ tend to $p_1\ne0$ as $w\to0$ in $U_\rho$.
If $q_1\ne0$, the expansions give
\begin{equation*}
 \frac{\phi(w)}{w}=q_1\operatorname{Log}w+O(1),\qquad
 \phi'(w)=q_1\operatorname{Log}w+O(1) .
\end{equation*}
The error terms are uniform since $0<\arg w<\pi$.
In either case \eqref{eq:lower} follows.
\end{proof}

This does not require $A'(0)\ne0$: when $\varepsilon=1$ and $A'(0)=0$, the lemma forces $B'(0)\ne0$.
The same estimates hold for the one-sided boundary values at $t\in I_\rho\setminus\{0\}$.
Indeed, $\operatorname{Log}w$ has a local holomorphic continuation through every such $t$, with its value determined from above.
Thus, \eqref{eq:rep} represents $\partial D$ by regular real-analytic arcs on the two punctured intervals.

\section{Regularity at the origin}\label{sec:regularity}

In this section, we use the conformal representation \eqref{eq:rep} to determine how the two analytic arcs of the free boundary meet at the origin.
When $\varepsilon=1$, the regularity depends on the order $m$ of the zero of $A$ at $0$.
A simple zero leads to a logarithmic modulus of continuity for the unit normal.
We exclude this case under the sign-changing condition \eqref{eq:sign} by showing that $D$ would lie locally on one side of $\{x=0\}$.
For $m\ge2$, the key to proving $C^{m-1,1}$ regularity of the graph $x=g(y)$ is the decay of $g'(y(t))$, which offsets the logarithmic singularity of $y^{(m)}(t)$.

If the boundary coincides with the imaginary axis, there is nothing further to prove.
If $\varepsilon=0$ in \eqref{eq:rep}, then $\phi=A+iB$ extends holomorphically through $0$ with nonzero derivative by Lemma~\ref{lem:order}.
Its restriction to a real interval therefore provides a regular real-analytic parametrization.

It remains to consider $\varepsilon=1$.
Write $\phi(t)=x(t)+iy(t)$ on $I_\rho$.
Taking boundary values from above in \eqref{eq:rep} yields
\begin{equation}\label{eq:trace}
 x(t)=\operatorname{sgn}(t)A(t),\qquad
 y(t)=B(t)+aA(t)\log|t|\qquad (0<|t|<\rho) .
\end{equation}
Both functions vanish at $0$ by continuity.
Let $m$ be the order of the zero of $A$ at $0$.
The cases $m=1$ and $m\ge2$ lead to different regularity properties.

\subsection{A simple zero}
\begin{proposition}\label{prop:simple}
Suppose that \eqref{eq:rep} holds with $\varepsilon=1$ and $b=A'(0)\ne0$.
Then the boundary is a $C^1$ graph $x=g(y)$ near $0$ and \eqref{eq:asymptotic} holds with $\sigma=\operatorname{sgn}(b)$.
Moreover, for every sufficiently small open rectangle $R$ about $0$ on which the graph representation is valid, one has
\begin{equation}\label{eq:side}
 D\cap R=\{(x,y)\in R:\sigma(x-g(y))>0\}\subset\{(x,y):\sigma x>0\}.
\end{equation}
\end{proposition}

\begin{proof}
Put $\ell(t)=\log\frac{1}{|t|}$ for $0<|t|<1$.
Since $A(t)=bt+O(t^2)$ and $B(t)=O(t)$, we obtain from \eqref{eq:trace}
\begin{equation}\label{eq:simple}
 \begin{aligned}
 x(t)&=b|t|+O(t^2),& x'(t)&=b\operatorname{sgn}(t)+O(|t|),\\
 y(t)&=-abt\ell(t)+O(|t|),& y'(t)&=-ab\ell(t)+O(1).
 \end{aligned}
\end{equation}
In the last equality we used
\begin{equation*}
 y'(t)=B'(t)+aA'(t)\log|t|+a\frac{A(t)}{t} .
\end{equation*}
Thus, after decreasing $\rho$, $y'$ has the same nonzero sign on both punctured intervals.
Since $y$ is continuous at $0$, it is strictly monotone on $I_\rho$.
Define $g$ on $y(I_\rho)$ by $g(y(t))=x(t)$.
Then $g(0)=0$ and
\begin{equation*}
 \frac{g(y(t))}{y(t)}=\frac{x(t)}{y(t)}\to0,\qquad
 g'(y(t))=\frac{x'(t)}{y'(t)}\to0 .
\end{equation*}
The first limit gives differentiability at $0$, and the second gives continuity of the derivative there.

To compute the leading constants, observe that
\begin{equation*}
 |y(t)|=a|b|\,|t|\ell(t)(1+o(1)),\qquad
 \ell(y(t))=\ell(t)-\log\ell(t)-\log(a|b|)+o(1) .
\end{equation*}
In particular, $\frac{\ell(y(t))}{\ell(t)}\to1$.
Using \eqref{eq:simple} again, we obtain
\begin{equation*}
 \frac{x(t)\ell(y(t))}{|y(t)|}\to\frac{\sigma}{a},\qquad
 g'(y(t))\ell(y(t))=-\frac{\operatorname{sgn}(t)}{a}+o(1).
\end{equation*}
For sufficiently small $t\ne0$, we have $\operatorname{sgn}(y(t))=-\sigma\operatorname{sgn}(t)$.
Since $\frac{1}{a}=\frac{\pi}{2}$, these are precisely the limits in \eqref{eq:asymptotic}.

It remains to determine which side of the graph belongs to $D$, which is essential for the assertion concerning the sign of the source.
By \eqref{eq:simple}, $\sigma g(y)>0$ for sufficiently small nonzero $y$.
For $s>0$, our choice of the logarithm gives $1+ia\operatorname{Log}(is)=ia\log s$.
Consequently
\begin{equation*}
 \phi(is)=iaA(is)\log s+iB(is)=-ab s\log s+O(s)\quad\text{as }s\downarrow0 .
\end{equation*}
The real part has sign $\sigma$ and magnitude comparable to $s|\log s|$, whereas the imaginary part is $O(s)$.
Since $g(y)=o(|y|)$, it follows that
\begin{equation*}
 \sigma\big(\operatorname{Re}\phi(is)-g(\operatorname{Im}\phi(is))\big)>0
\end{equation*}
for all sufficiently small $s>0$.
The points $\phi(is)$ lie in $D$.
In a sufficiently small rectangle, the graph separates the rectangle into two connected open sets, and the Lipschitz domain $D$ occupies exactly one of them.
The preceding inequality determines which one.
Every point in that set satisfies $\sigma x>\sigma g(y)\ge0$, including when $y=0$.
This proves \eqref{eq:side}.
\end{proof}

In particular, the simple zero in Proposition~\ref{prop:simple} precludes \eqref{eq:sign}.
We next determine the modulus of continuity of the unit normal, distinguishing its oscillation relative to the normal at $0$ from its oscillation between two points of the arc.
Euclidean distance in $\R^2$ is used in both cases.

\begin{corollary}\label{cor:modulus}
Under the assumptions of Proposition~\ref{prop:simple}, let $P(y)=(g(y),y)$ and let $\Gamma=\{P(y):|y|<\delta\}$ for $\delta>0$ sufficiently small.
For the interior unit normal $\nu$ set
\begin{equation*}
 \omega_0(h)=\sup_{\substack{P\in\Gamma\\ |P|\le h}}|\nu(P)-\nu(0)|,\qquad
 \omega(h)=\sup_{\substack{P,Q\in\Gamma\\ |P-Q|\le h}}|\nu(P)-\nu(Q)|.
\end{equation*}
Then
\begin{equation*}
 \lim_{h\downarrow0}\omega_0(h)\log\frac{1}{h}=\frac{\pi}{2},\qquad
 \lim_{h\downarrow0}\omega(h)\log\frac{1}{h}=\pi .
\end{equation*}
In particular, $\Gamma$ is not $C^{1,\alpha}$ near $0$ for any $\alpha>0$.
\end{corollary}

\begin{proof}
Write $\ell(s)=\log\frac{1}{|s|}$ as before.
By \eqref{eq:side} we have $\nu(P(y))=N(g'(y))$, where
\begin{equation*}
 N(p)=\sigma\frac{(1,-p)}{\sqrt{1+p^2}},\qquad
 N'(p)=-\sigma\frac{(p,1)}{(1+p^2)^{\frac{3}{2}}}.
\end{equation*}
In particular, $|N'(p)|=\frac{1}{1+p^2}$, so $N$ is $1$-Lipschitz and $|N'(0)|=1$.
For $0<r<\delta$ put
\begin{equation*}
 E(r)=\sup_{0<|s|\le r}\left|\ell(s)|g'(s)|-\frac{\pi}{2}\right|.
\end{equation*}
The two one-sided limits in \eqref{eq:asymptotic} give $E(r)\to0$ as $r\downarrow0$.
Since $g'(0)=0$ and $\ell(s)\ge\ell(r)$ for $0<|s|\le r$, we have
\begin{equation*}
 \ell(r)\sup_{|s|\le r}|g'(s)|\le\frac{\pi}{2}+E(r).
\end{equation*}

If $|P(y)|\le h$, then $|y|\le h$, and the last estimate gives
$\ell(h)\omega_0(h)\le\frac{\pi}{2}+E(h)$.
For the reverse inequality, take $y=\frac{h}{2}$.
Since $g(y)=o(|y|)$, we have $|P(y)|=(1+o(1))\frac{h}{2}<h$ for sufficiently small $h$.
Moreover, $\ell(y)=\ell(h)+\log 2$.
Expanding $N$ at $0$ and using \eqref{eq:asymptotic} yields
\begin{equation*}
 \ell(h)|\nu(P(y))-\nu(0)|
 =(1+o(1))\ell(h)|g'(y)|\longrightarrow\frac{\pi}{2}.
\end{equation*}
This proves the first limit.

For the lower bound for $\omega$, take $y_\pm=\pm\frac{h}{3}$.
The distance between the two points is $\big(\frac{2}{3}+o(1)\big)h$, and hence is less than $h$.
By \eqref{eq:asymptotic}, $\ell(h)g'(y_\pm)\to\pm\sigma\frac{\pi}{2}$.
Thus
\begin{equation*}
 \ell(h)\big(\nu(P(y_+))-\nu(P(y_-))\big)
 =N'(0)\ell(h)\big(g'(y_+)-g'(y_-)\big)+o(1)
 \longrightarrow \sigma\pi N'(0).
\end{equation*}
Taking lengths yields $\liminf_{h\downarrow0}\ell(h)\omega(h)\ge\pi$.

For the upper bound, we also need an estimate away from $0$.
We estimate pairs near $0$ using the asymptotics of $g'$ and pairs away from $0$ using a bound on $g''$.
Differentiating \eqref{eq:trace} for $t\ne0$ gives
\begin{equation*}
 x''(t)=\operatorname{sgn}(t)A''(t),\qquad
 y''(t)=B''(t)+aA''(t)\log|t|+2a\frac{A'(t)}{t}-a\frac{A(t)}{t^2}.
\end{equation*}
Since $A(0)=0$, we have $|x''(t)|\le C$ and $|y''(t)|\le\frac{C}{|t|}$.
By \eqref{eq:simple}, $|y'(t)|\asymp\ell(t)$ and $|x'(t)|$ is bounded.
It follows that
\begin{equation*}
 |g''(y(t))|
 =\left|\frac{x''(t)y'(t)-x'(t)y''(t)}{y'(t)^3}\right|
 \le\frac{C}{|t|\ell(t)^3}
 \le\frac{C'}{|y(t)|\ell(y(t))^2}.
\end{equation*}
The last step uses $|y(t)|\asymp |t|\ell(t)$ and $\ell(y(t))\sim\ell(t)$.

Choose $\delta<e^{-2}$ sufficiently small that this bound holds for $0<|y|<\delta$.
Suppose that $0<2h<\delta$ and $|P(y_1)-P(y_2)|\le h$.
Then $|y_1-y_2|\le h$.
If $\min(|y_1|,|y_2|)\le h$, both parameters have absolute value at most $2h$, and
\begin{equation*}
 |g'(y_1)-g'(y_2)|\le 2\sup_{|s|\le2h}|g'(s)|
 \le\frac{\pi+2E(2h)}{\ell(2h)}.
\end{equation*}
Otherwise, the two parameters have the same sign, since parameters of opposite signs would be more than $2h$ apart.
Every point of the interval between them then has absolute value greater than $h$.
The function $s\mapsto\frac{1}{s\ell(s)^2}$ is decreasing on $(0,\delta)$, as can be seen by differentiating $s\ell(s)^2$.
The mean value theorem therefore yields
\begin{equation*}
 |g'(y_1)-g'(y_2)|\le\frac{C|y_1-y_2|}{h\ell(h)^2}
 \le\frac{C}{\ell(h)^2}.
\end{equation*}
These estimates are uniform over all admissible pairs.
Since $N$ is $1$-Lipschitz and $\frac{\ell(2h)}{\ell(h)}\to1$, we obtain
$\limsup_{h\downarrow0}\ell(h)\omega(h)\le\pi$.
Finally, a $C^{1,\alpha}$ arc would satisfy $\omega_0(h)\le Ch^\alpha$, contradicting the first limit.
\end{proof}

\subsection{A higher-order zero}
\begin{proposition}\label{prop:higher}
Suppose that \eqref{eq:rep} holds with $\varepsilon=1$ and that $A$ has a zero of order $m\ge2$ at $0$.
Then $d=B'(0)\ne0$ and $\partial D$ is a graph $x=g(y)$ near $0$, where $g\in C^{m-1,1}$.
One has $g^{(j)}(0)=0$ for $0\le j\le m-1$ and
\begin{equation}\label{eq:jump}
 \lim_{t\to0^\pm}g^{(m)}(y(t))=\pm\frac{A^{(m)}(0)}{d^m}.
\end{equation}
In particular, $g^{(m-1)}$ is not differentiable at $0$, so the $C^{m-1,1}$ regularity is optimal.
\end{proposition}

\begin{proof}
Since $A'(0)=0$, Lemma~\ref{lem:order} gives $d\ne0$.
The function $t^m\log|t|$, defined to be zero at $0$, belongs to $C^{m-1}$, and its derivatives of orders less than $m$ vanish at $0$.
This follows by differentiating on the two punctured intervals, where its derivative of order $j<m$ is $O(|t|^{m-j}(1+|\log|t||))$, and then taking successive difference quotients at $0$.
The same assertion holds for $t^m\operatorname{sgn}(t)$.
Factoring $t^m$ out of $A(t)$ in \eqref{eq:trace}, we conclude that $x,y\in C^{m-1}$, $y'(0)=d$, and $x^{(j)}(0)=0$ for $j<m$.

By continuity, we may assume that $|y'(t)|\ge\frac{|d|}{2}$ near $0$.
Thus, $y$ has a $C^{m-1}$ inverse there, with $|y(t)|\asymp|t|$.
The function $g$ defined by $g(y(t))=x(t)$ belongs to $C^{m-1}$ and satisfies
\begin{equation*}
 |g(y(t))|\le C|t|^m\le C'|y(t)|^m .
\end{equation*}
Its Taylor polynomial at $0$ of degree $m-1$ must therefore vanish.
This proves the assertion about $g^{(j)}(0)$ for $j<m$.
For $t\ne0$ we have
\begin{equation}\label{eq:highbounds}
 \begin{aligned}
 x^{(m)}(t)&=\operatorname{sgn}(t)A^{(m)}(t),&
 y^{(m)}(t)&=O(1+|\log|t||),\\
 g'(y(t))&=\frac{x'(t)}{y'(t)}=O(|t|^{m-1}),&
 y'(t)&\longrightarrow d .
 \end{aligned}
\end{equation}
We differentiate $x(t)=g(y(t))$ a total of $m$ times on each of the two punctured intervals, where all the functions are real analytic.
The terms containing the highest derivatives of $g$ and $y$ give
\begin{equation}\label{eq:chain}
 x^{(m)}(t)=g^{(m)}(y(t))y'(t)^m+g'(y(t))y^{(m)}(t)+E(t).
\end{equation}
If $m=2$, then $E=0$.
If $m\ge3$, each term in $E$ is a constant multiple of an expression of the form
\begin{equation*}
 g^{(j)}(y(t))\prod_{i=1}^j y^{(k_i)}(t),\qquad
 2\le j\le m-1,\quad k_i\ge1,\quad k_1+\cdots+k_j=m .
\end{equation*}
Each $k_i$ is at most $m-1$, and hence each factor in the product is bounded.
Since $g^{(j)}(0)=0$ for these values of $j$, we have $E(t)\to0$.
The only term involving a possibly unbounded derivative of $y$ is controlled by \eqref{eq:highbounds}, which yields
\begin{equation*}
 |g'(y(t))y^{(m)}(t)|
 \le C|t|^{m-1}(1+|\log|t||)\longrightarrow0 .
\end{equation*}
Dividing \eqref{eq:chain} by $y'(t)^m$ we conclude that
\begin{equation*}
 g^{(m)}(y(t))=\frac{\operatorname{sgn}(t) A^{(m)}(t)}{y'(t)^m}+o(1).
\end{equation*}
This proves \eqref{eq:jump}.

In particular, there exists $M<\infty$ such that $|g^{(m)}|\le M$ on the two punctured intervals in the $y$ variable.
Write $v=g^{(m-1)}$.
Since $v$ is continuous at $0$, the mean value theorem applies on each side up to $0$.
For $y_1<0<y_2$, it gives
\begin{equation*}
 |v(y_2)-v(y_1)|\le |v(y_2)-v(0)|+|v(0)-v(y_1)|
 \le M(|y_2|+|y_1|)=M|y_2-y_1|.
\end{equation*}
This proves $g\in C^{m-1,1}$ on a whole interval about $0$.
On the other hand, for each $y\ne0$ sufficiently small there is $\xi_y$ strictly between $0$ and $y$ such that
\begin{equation*}
 \frac{v(y)-v(0)}{y}=g^{(m)}(\xi_y).
\end{equation*}
The two one-sided limits of this quotient are the values in \eqref{eq:jump}, with their order reversed if $d<0$.
They differ since $A^{(m)}(0)\ne0$, so $v$ is not differentiable at $0$.
\end{proof}

\subsection{Consequences of the representation}
\begin{proof}[\bfseries Proof of the classification in Theorem~\ref{thm:classification}]
By Proposition~\ref{prop:reflection}, either $\partial D$ agrees with $\{x=0\}$ near $0$ or the representation \eqref{eq:rep} holds.
The straight line gives the first alternative.
The same conclusion holds if $\varepsilon=0$, since $\phi=A+iB$ then extends holomorphically across $0$.
Indeed, $A'(0)$ and $B'(0)$ are real, so Lemma~\ref{lem:order} gives $\phi'(0)=A'(0)+iB'(0)\ne0$.

Suppose that $\varepsilon=1$ and let $m$ be the order of the zero of $A$ at $0$.
If $m\ge2$, Proposition~\ref{prop:higher} gives a graph $x=g(y)$ with $g(0)=g'(0)=0$ and $g\in C^{m-1,1}$.
Since $y'(0)=B'(0)\ne0$, the two limits in \eqref{eq:jump} are the one-sided limits of $g^{(m)}$ at $0$, in reverse order if $B'(0)<0$.
They are nonzero and opposite, as asserted in the second alternative.

If $m=1$, Proposition~\ref{prop:simple} gives a $C^1$ graph with $g(0)=g'(0)=0$.
The asymptotics \eqref{eq:asymptotic} and the inclusion \eqref{eq:side} give the third alternative with $\sigma=\operatorname{sgn}(A'(0))$.

In the last two alternatives the tangent line is $\{x=0\}$.
The projection of any regular parametrization onto this line has nonzero derivative at $0$.
Thus, by the inverse function theorem, any higher regularity of the arc would carry over to $g$.
In the second alternative, $g$ is $C^{1,1}$ but fails to be $C^m$ by \eqref{eq:jump}.
In the third alternative, Corollary~\ref{cor:modulus} rules out $C^{1,\alpha}$ for every $\alpha>0$.
Hence the three alternatives are mutually exclusive.
Real analyticity away from $0$ follows from the argument at the end of Section~\ref{sec:representation}.
\end{proof}

\begin{proof}[\bfseries Proof of the regularity assertions of Theorems~\ref{thm:main} and \ref{thm:sharp}]
Each alternative in Theorem~\ref{thm:classification} gives a $C^1$ free boundary near $0$, proving the regularity assertion of Theorem~\ref{thm:main}.

Assume now that \eqref{eq:sign} holds.
In the third alternative, \eqref{eq:side} would give $D\cap B_r\subset\{\sigma x>0\}$ for all sufficiently small $r>0$, contrary to \eqref{eq:sign}.
In the first alternative the analytic arc is locally a graph with bounded second derivative, after a rotation if necessary.
In the second, Proposition~\ref{prop:higher} gives a Lipschitz first derivative for $m=2$ and a continuous second derivative for $m\ge3$.
Thus $\partial D$ is $C^{1,1}$ near $0$ in both cases.

Finally, if the tangent line at $0$ differs from $\{x=0\}$, the last two alternatives are excluded since $g'(0)=0$ in both.
Hence $\partial D$ is real analytic near $0$.
\end{proof}

Examples realizing the alternatives are given in Section~\ref{sec:examples}.

\begin{corollary}\label{cor:density}
Under the assumptions of Theorem~\ref{thm:main}, if both $D\cap\{x_1>0\}$ and $D\cap\{x_1<0\}$ have positive upper area density at $0$, then $\partial D$ is real analytic near $0$.
\end{corollary}
\begin{proof}
For $r>0$, write $D_r=\{X:rX\in D\}$ and let $H=\{X\cdot\nu>0\}$.
The $C^1$ regularity established above implies that $\chi_{D_r}\to\chi_H$ almost everywhere as $r\downarrow0$.
Indeed, in coordinates along the tangent and normal directions, the graph defining $D$ is given by a $C^1$ function $f$ with $f(0)=f'(0)=0$.
For any fixed $M>0$ and all sufficiently small $r>0$,
\begin{equation*}
 \sup_{|t|\le M}\left|\frac{f(rt)}{r}\right|
 \le M\sup_{|s|\le rM}|f'(s)|\longrightarrow0 .
\end{equation*}
This proves the convergence at every point off the tangent line.
Consequently the two densities exist and are given by
\begin{equation*}
 \lim_{r\downarrow0}\frac{|D\cap B_r\cap\{\pm x_1>0\}|}{|B_r|}
 =\frac{|H\cap B_1\cap\{\pm X_1>0\}|}{|B_1|}.
\end{equation*}
For instance, if $\gamma=\arccos\nu_1$, the two sectors on the right have angles $\pi-\gamma$ and $\gamma$, respectively.
The densities are thus $\frac{\pi-\gamma}{2\pi}$ and $\frac{\gamma}{2\pi}$, and both are positive precisely when $\partial H\ne\{X_1=0\}$.
The assertion follows from the transversality conclusion above.
\end{proof}

\section{Uniqueness of the cubic blowup}\label{sec:blowup}

We now use the $C^1$ regularity of the free boundary established in Section~\ref{sec:regularity} to prove uniqueness of the cubic blowup.
Since the tangent half-plane is unique, any two blowup limits differ by a harmonic function that vanishes on the opposite half-plane and hence everywhere.
We derive the growth estimates needed for compactness directly from the conformal representation (see also \cite[Theorem 1.7]{SS}).

\begin{lemma}\label{lem:growth}
There exist $r_0>0$ and $C>0$ such that
\begin{equation}\label{eq:growth}
 |u(X)|+|X||\nabla u(X)|+|X|^2|\nabla^2u(X)|\le C|X|^3
 \qquad\text{for a.e. }X\in B_{r_0}.
\end{equation}
\end{lemma}
\begin{proof}
We claim that $|F(z)|\le C|z|^2$ and $|F'(z)|\le C|z|$ for $z\in D$ sufficiently close to $0$.
Let $\rho>0$ be small enough for the conclusions of Section~\ref{sec:representation} to hold.
Since $\Omega$ agrees with $D$ near $0$ and $\phi^{-1}$ is continuous on $\overline\Omega$ with $\phi^{-1}(0)=0$, we may choose $\delta>0$ such that
\begin{equation*}
 D\cap B_\delta=\Omega\cap B_\delta\subset\phi(U_\rho).
\end{equation*}
If $F\circ\phi$ vanishes identically in $U_\rho$, then $F$ and $F'$ both vanish in $D\cap B_\delta$.
Otherwise, for each $z\in D\cap B_\delta$, write $z=\phi(w)$ with $w\in U_\rho$ and apply \eqref{eq:rep} and \eqref{eq:lower}.
Since $A(0)=0$ and $A'$ is bounded on a smaller disk,
\begin{equation*}
 |F(z)|=|A(w)|^2\le C|w|^2\le C'|z|^2,\qquad
 |F'(z)|=\left|\frac{2A(w)A'(w)}{\phi'(w)}\right|\le C|w|\le C'|z|.
\end{equation*}
The identity $2(u_x-iu_y)=x^2-F(z)$, together with its derivatives in $x$ and $y$, gives
\begin{equation*}
 |\nabla u(z)|\le C|z|^2,\qquad |\nabla^2u(z)|\le C|z|\qquad (z\in D)
\end{equation*}
near $0$.
The gradient estimate holds up to the boundary by continuity, and both estimates are trivial in the exterior.
Since $\partial D$ has area zero and $u\in C^{1,1}_{\mathrm{loc}}$, this gives the Hessian estimate almost everywhere.
Integrating the gradient along the segment from $0$ to $X$ proves \eqref{eq:growth}.
\end{proof}

\begin{proof}[\bfseries Proof of Theorem~\ref{thm:main}]
The regularity assertion was proved in Section~\ref{sec:regularity}.
Take an arbitrary sequence $r_j\downarrow0$ and fix $R>0$.
Once $r_j R<r_0$, the chain rule and \eqref{eq:growth} give
\begin{equation*}
 \sup_{B_R}|u_{r_j}|\le CR^3,\qquad
 \sup_{B_R}|\nabla u_{r_j}|\le CR^2,\qquad
 \|\nabla^2 u_{r_j}\|_{L^\infty(B_R)}\le CR.
\end{equation*}
Indeed, the factors in front of $u$, $\nabla u$ and $\nabla^2u$ evaluated at $r_j X$ are $\frac{1}{r_j^3}$, $\frac{1}{r_j^2}$ and $\frac{1}{r_j}$, respectively.
In particular, the gradients are uniformly Lipschitz on $B_R$.
By the Arzel\`a--Ascoli theorem and a diagonal argument, a subsequence converges in $C^1_{\mathrm{loc}}(\R^2)$ to some $v$.

Let $H=\{X\cdot\nu>0\}$.
As in the proof of Corollary~\ref{cor:density}, write $D_r=\{X:rX\in D\}$.
Local uniform convergence of the rescaled graphs gives $\chi_{D_{r_j}}\to\chi_H$ almost everywhere.
Moreover, each compact subset of $\{X\cdot\nu<0\}$ has positive distance from the tangent line and is disjoint from $\overline{D_{r_j}}$ for all sufficiently large $j$.
Thus, $v=0$ in that half-plane.
For each $\eta\in C^\infty_c(\R^2)$, the rescaled equation gives, along the subsequence,
\begin{equation*}
 \int_{\R^2}v\Delta\eta\,dX
 =\lim_{j\to\infty}\int_{D_{r_j}}X_1\eta(X)\,dX
 =\int_H X_1\eta(X)\,dX .
\end{equation*}
Here, $\operatorname{supp}\eta\subset B_{\frac{2}{r_j}}$ for sufficiently large $j$, and we have used dominated convergence.
Thus
\begin{equation}\label{eq:limit}
 \Delta v=X_1\chi_H\quad\text{in }\R^2,\qquad v=0\quad\text{in }\{X\cdot\nu<0\}.
\end{equation}

For completeness, put $s=X\cdot\nu$.
In $H$ we have
\begin{equation*}
 \Delta\left(\frac{X_1s^2}{2}\right)=X_1+2\nu_1s,\qquad
 \Delta\left(-\frac{\nu_1s^3}{3}\right)=-2\nu_1s .
\end{equation*}
Both polynomials vanish together with their first derivatives on $s=0$.
Their sum, extended by zero to $s\le0$, therefore solves \eqref{eq:limit} and is precisely $v_\nu$ in \eqref{eq:profile}.
This agrees with the half-plane calculation in \cite[Remark 3.7]{SS}.
The difference $v-v_\nu$ is distributionally harmonic in $\R^2$ and vanishes in an open half-plane.
Weyl's lemma and unique continuation for harmonic functions therefore give $v=v_\nu$ everywhere.
If the convergence in \eqref{eq:profile} failed, we could choose a ball $B_R$, a number $\varepsilon>0$, and a sequence $r_j\downarrow0$ such that $\|u_{r_j}-v_\nu\|_{C^1(\overline B_R)}\ge\varepsilon$ for every $j$.
This contradicts the subsequence convergence just proved.
\end{proof}

\section{Construction of solutions and sharpness}\label{sec:examples}

We reverse the argument of Section~\ref{sec:representation} by prescribing a conformal map $\phi$ and recovering $u$ from $F\circ\phi=A^2$.
If $x_1\chi_D$ takes both signs in $B_2$, the unit normal may still have only a logarithmic modulus of continuity at $0$.
When the source changes sign in every neighborhood of $0$, we show that $C^{1,1}$ regularity is optimal by constructing a free boundary that is not twice differentiable there.

\subsection{Recovering the solution from the boundary}
\begin{lemma}\label{lem:construction}
Let $A$ be a polynomial with real coefficients and $A(0)=0$.
For $\beta\in\R$ set
\begin{equation}\label{eq:family}
 L(w)=1+ia\operatorname{Log}w,\qquad
 \phi(w)=i\beta w+A(w)L(w)\quad(w\in U_\rho),\qquad \phi(0)=0 .
\end{equation}
Suppose that for some $c>0$ either $\operatorname{Im}\phi'\ge c$ throughout $U_\rho$ or $\operatorname{Im}\phi'\le-c$ throughout $U_\rho$.
Then $\Omega=\phi(U_\rho)$ is a bounded Lipschitz domain with $0\in\partial\Omega$.
For each $0<R<c\rho$ there is a function $U\in C^{1,1}_{\mathrm{loc}}(B_R)$ such that
\begin{equation}\label{eq:localexample}
 \Delta U=x\chi_\Omega\quad\text{in }B_R,\qquad
 U|_{B_R\setminus\overline\Omega}=0 .
\end{equation}
The portion of $\partial\Omega$ in $B_R$ lies on the curve
\begin{equation}\label{eq:curve}
 x(t)=\operatorname{sgn}(t)A(t),\qquad
 y(t)=\beta t+aA(t)\log|t|\qquad(0<|t|<\rho)
\end{equation}
with the value $(0,0)$ at $t=0$.
\end{lemma}

\begin{proof}
Since $A(0)=0$, the map $\phi$ extends continuously to the closed half-disk.
For $w_1,w_2\in U_\rho$ with $w_1\ne w_2$, convexity gives
\begin{equation*}
 \frac{\phi(w_2)-\phi(w_1)}{w_2-w_1}
 =\int_0^1\phi'(w_1+s(w_2-w_1))\,ds.
\end{equation*}
By the fixed-sign assumption, the imaginary part of the integral has magnitude at least $c$.
Thus, by continuity,
\begin{equation}\label{eq:injective}
 |\phi(w_2)-\phi(w_1)|\ge c|w_2-w_1|\qquad(w_1,w_2\in\overline{U_\rho}).
\end{equation}
In particular, $\phi$ is injective even on the closed half-disk.
By compactness, it is a homeomorphism of the closed half-disk onto its image, which equals $\overline\Omega$ by continuity.
Since $\phi'$ is nonvanishing in $U_\rho$, the set $\Omega$ is open and $\phi$ maps the boundary of $U_\rho$ onto $\partial\Omega$.
In particular, $0\in\partial\Omega$.
The inverse $\psi$ is holomorphic in $\Omega$ and satisfies $|\psi'|\le\frac{1}{c}$ there.
Taking $w_1=0$ in \eqref{eq:injective} shows that the image of the semicircle $|w|=\rho$ does not meet $B_R$.
The diameter has image \eqref{eq:curve} by the boundary values of the logarithm.

To check that $\Omega$ is Lipschitz at $0$, observe that, by passage to the boundary, $y'$ has a fixed sign and $|y'|\ge c$ on both punctured intervals.
Integrating on each side and using continuity at $0$ gives
\begin{equation*}
 |y(t_2)-y(t_1)|\ge c|t_2-t_1|\qquad(t_1,t_2\in I_\rho).
\end{equation*}
The function $x(t)$ is Lipschitz since $A(0)=0$ and $A'$ is bounded.
Indeed, when $t_1<0<t_2$ we have
\begin{equation*}
 |x(t_2)-x(t_1)|\le |A(t_2)|+|A(t_1)|
 \le \sup_{I_\rho}|A'|\,|t_2-t_1|.
\end{equation*}
Together with the lower bound for $|y(t_2)-y(t_1)|$, this shows that the image of the diameter is a Lipschitz graph over the $y$-axis.
Using the local branch of the logarithm, the map extends holomorphically with nonzero derivative near the remaining boundary points of $U_\rho$.
In particular, the angles at the two endpoints of the diameter remain right angles in the image.
This proves the assertion concerning the domain.

Define a holomorphic function $J$ on $\Omega$ by
\begin{equation}\label{eq:primitive}
 J(\phi(w))=\int_0^w A(\zeta)^2\phi'(\zeta)\,d\zeta .
\end{equation}
The integral may be taken along the radial segment.
Indeed, the integrand is the sum of a polynomial and a polynomial times $\operatorname{Log}\zeta$, and is $O(|\zeta|^2(1+|\log|\zeta||))$ near $0$.
For instance, for any nonnegative integer $k$, we have
\begin{equation*}
 \int_0^w \zeta^k\operatorname{Log}\zeta\,d\zeta
 =\frac{w^{k+1}}{k+1}\left(\operatorname{Log}w-\frac{1}{k+1}\right).
\end{equation*}
Thus termwise integration gives a primitive continuous up to the diameter and vanishing at $0$.
By differentiating \eqref{eq:primitive} we get
\begin{equation}\label{eq:primitiveprime}
 J'(z)=A(\psi(z))^2,\qquad
 J''(z)=2A(\psi(z))A'(\psi(z))\psi'(z).
\end{equation}
In particular, $J'$ extends continuously to the boundary and $J''$ is bounded in $\Omega$.

For $z=x+iy\in\Omega$ set
\begin{equation}\label{eq:inverse}
 U(z)=\frac{x^3}{6}-\frac{1}{2}\operatorname{Re}J(z).
\end{equation}
In $\Omega$ one has $\Delta U=x$ and
\begin{equation}\label{eq:inversegradient}
 U_x-iU_y=\frac{1}{2}\big(x^2-A(\psi(z))^2\big).
\end{equation}
On the image of the diameter, the right-hand side vanishes since $x(t)^2=A(t)^2$.
Hence, $\nabla U$ extends continuously to the arc with value zero.
For $t\ne0$, the functions extend smoothly from the interior up to the arc, so that
\begin{equation*}
 \frac{d}{dt}U(\phi(t))=\nabla U(\phi(t))\cdot(x'(t),y'(t))=0.
\end{equation*}
The two constants on the punctured intervals are both zero by continuity of \eqref{eq:primitive} at $0$.
Thus $U$ and $\nabla U$ vanish on $\partial\Omega\cap B_R$.

Extend $U$ by zero in $B_R\setminus\Omega$ and denote the extension by $\widetilde U$.
We verify the equation across the arc.
By \eqref{eq:primitiveprime} and \eqref{eq:inverse}, $U$ and its derivatives up to order two are bounded in $\Omega$.
In particular, $U$ and $U_i=\partial_i U$ have traces on the Lipschitz boundary of $\Omega$, given by their continuous boundary values.
Let $\eta\in C_c^\infty(B_R)$ and extend $\eta$ by zero to $\R^2$.
The set $\partial\Omega\cap\operatorname{supp}\eta$ is contained in the image of the diameter since $R<c\rho$.
Both traces vanish on this part of the boundary.
No boundary condition is needed on the image of the outer semicircle.

Writing $n$ for the exterior unit normal to $\Omega$, integration by parts gives
\begin{equation*}
 \begin{aligned}
 \int_{B_R}\widetilde U\,\partial_i\eta
 &= -\int_\Omega U_i\eta+\int_{\partial\Omega} U\eta n_i\,dS
 =-\int_\Omega U_i\eta,\\
 \int_\Omega U_i\,\partial_j\eta
 &= -\int_\Omega U_{ij}\eta+\int_{\partial\Omega} U_i\eta n_j\,dS
 =-\int_\Omega U_{ij}\eta .
 \end{aligned}
\end{equation*}
Consequently $\partial_i\widetilde U=\chi_\Omega U_i$ and $\partial_{ij}\widetilde U=\chi_\Omega U_{ij}$ in the sense of distributions in $B_R$.
Taking the trace of the Hessian gives $\Delta\widetilde U=x\chi_\Omega$.
Moreover, the weak second derivatives are bounded, so $\widetilde U\in W^{2,\infty}_{\mathrm{loc}}(B_R)$.
Its $C^{1,1}_{\mathrm{loc}}$ representative agrees with the continuous extension just defined.
This proves \eqref{eq:localexample}.
\end{proof}

In each application we take $\lambda=\frac{R}{2}$ and put
\begin{equation}\label{eq:dilate}
 D=\frac{1}{\lambda}\Omega,\qquad u(X)=\frac{U(\lambda X)}{\lambda^3}\qquad(X\in B_2),
\end{equation}
where $U$ denotes the zero extension.
Then $D$ is a Lipschitz domain with $0\in\partial D$, and $u\in C^{1,1}_{\mathrm{loc}}(B_2)$ vanishes in $B_2\setminus\overline D$.
Since $\lambda B_2=B_R$, we have
\begin{equation*}
 \Delta u(X)=\frac{1}{\lambda}(\Delta U)(\lambda X)
 =\frac{\lambda X_1}{\lambda}\chi_\Omega(\lambda X)=X_1\chi_D(X).
\end{equation*}
This verifies all the assumptions in \eqref{eq:main}.
If the original graph is $x=g(y)$, the new graph is $X_1=g_\lambda(X_2)$, where
\begin{equation*}
 g_\lambda(Y)=\frac{g(\lambda Y)}{\lambda},\qquad
 g_\lambda'(Y)=g'(\lambda Y).
\end{equation*}
Thus the change of scale preserves regularity.
It also preserves the limits in \eqref{eq:asymptotic}, since $\ell(\lambda Y)=\ell(Y)-\log\lambda$.
For the corresponding arcs, the two moduli in Corollary~\ref{cor:modulus} at distance $h$ after dilation equal the original moduli at distance $\lambda h$.
The constants in that corollary are therefore unchanged as well.

By \eqref{eq:inversegradient}, the function $F$ in \eqref{eq:F} for the unscaled solution satisfies $F\circ\phi=A^2$.
If $A$ vanishes identically, the diameter maps to a straight segment.
Otherwise, take $0<\rho_0<\rho$ so small that $A$ has no zero other than $0$ in $\{|w|<\rho_0\}$.
On $U_{\rho_0}$, we have \eqref{eq:rep} with $\varepsilon=1$ and $B(w)=\beta w$, so Section~\ref{sec:regularity} applies to the unscaled graph.
This restriction concerns only the local analysis of the boundary; we retain the original $\Omega=\phi(U_\rho)$ and $R$ in \eqref{eq:dilate}.

\subsection{An example with logarithmic modulus of continuity}
Take $\beta=0$, $A(w)=w$ and $0<\rho<e^{-2}$ in Lemma~\ref{lem:construction}.
Then
\begin{equation*}
 \phi(w)=w(1+ia\operatorname{Log}w),\qquad
 \operatorname{Im}\phi'(w)=a(1+\log|w|)<-a .
\end{equation*}
Thus one may take any $0<R<a\rho$.
In this case \eqref{eq:primitive} has the explicit form
\begin{equation*}
 J(\phi(w))=\frac{w^3}{3}\left(1+ia\left(\operatorname{Log}w+\frac{2}{3}\right)\right).
\end{equation*}
Indeed, the derivative of the right-hand side is $w^2\phi'(w)$, and the expression tends to zero at $0$.
On the positive half of the diameter, the real part of the factor in parentheses equals $1$;
on the negative half, it equals $1-a\pi=-1$.
Thus, $\operatorname{Re}J(\phi(t))=\frac{|t|^3}{3}$ on both sides.
Since $x(t)=|t|$, this also verifies directly that $U(\phi(t))=0$.

The curve in \eqref{eq:curve} is now given by
\begin{equation}\label{eq:firstexample}
 x(t)=|t|,\qquad y(t)=at\log|t|.
\end{equation}
In particular, $g'(0)=0$ and
\begin{equation*}
 g'(y(t))=\frac{\operatorname{sgn}(t)}{a(1+\log|t|)} .
\end{equation*}
Put $T=\ell(t)$, so $|t|=e^{-T}$.
For each $\alpha>0$ we have
\begin{equation*}
 \frac{|g'(y(t))-g'(0)|}{|y(t)|^\alpha}
 =\frac{e^{\alpha T}}{a^{1+\alpha}(T-1)T^\alpha}
 \longrightarrow\infty\qquad\text{as }T\to\infty.
\end{equation*}
This gives the third alternative of Theorem~\ref{thm:classification}.

We emphasize that the source in this example is nonnegative.
Indeed, for $w=re^{i\theta}\in U_\rho$, we have
\begin{equation*}
 \operatorname{Re}\phi(w)
 =r\big((1-a\theta)\cos\theta-a\log r\sin\theta\big)>0 .
\end{equation*}
The factors $1-a\theta$ and $\cos\theta$ have the same sign on either side of $\frac{\pi}{2}$, and the last term in parentheses is positive.
Thus, the entire domain lies in $\{x>0\}$.

This example also allows both constants in Corollary~\ref{cor:modulus} to be computed directly.
For $t=e^{-T}>0$ put $q=a(T-1)$ and let $P_\pm=\phi(\pm t)$.
The boundary formula and \eqref{eq:side} give
\begin{equation*}
 P_\pm=(t,\mp atT),\qquad
 \nu(P_\pm)=\frac{(q,\pm1)}{\sqrt{1+q^2}},\qquad \nu(0)=(1,0).
\end{equation*}
Figure~\ref{fig:fb-normals} shows the three normals and the two chords used in the comparison.

\begin{figure}[!htb]
\centering
\scalebox{.955}{\FBNormals}
\caption{The logarithmic example, with $P_\pm=\phi(\pm t)$. As $t\downarrow0$, the ratio of the chord lengths $\frac{d_2}{d_0}$ tends to $2$, while the two logarithmic factors are asymptotically equivalent.}
\label{fig:fb-normals}
\end{figure}

The distances $h_0=|P_+|$ and $h_2=|P_+-P_-|$ are $t\sqrt{1+a^2T^2}$ and $2atT$, respectively.
Both $\ell(h_0)$ and $\ell(h_2)$ are asymptotic to $T$.
Consequently
\begin{equation*}
 \begin{aligned}
 \ell(h_0)|\nu(P_+)-\nu(0)|
 &=\ell(h_0)\sqrt{2-\frac{2q}{\sqrt{1+q^2}}}
 \longrightarrow\frac{1}{a}=\frac{\pi}{2},\\
 \ell(h_2)|\nu(P_+)-\nu(P_-)|
 &=\frac{2\ell(h_2)}{\sqrt{1+q^2}}
 \longrightarrow\frac{2}{a}=\pi .
 \end{aligned}
\end{equation*}
For the first limit, rationalizing the expression under the square root gives
$\frac{2}{\sqrt{1+q^2}(\sqrt{1+q^2}+q)}$.
These choices of points give the asymptotic lower bounds.
The uniform upper bounds for all pairs follow from the proof of Corollary~\ref{cor:modulus}.

\subsection{Change of sign in the ball}
In \eqref{eq:family} let
\begin{equation*}
 \rho=1,\qquad \beta=-60,\qquad A(w)=w(1-4w).
\end{equation*}
The term $-60iw$ ensures injectivity on a half-disk large enough to include the change of sign.
Indeed, $\phi'=-60i+(1-8w)L(w)+ia(1-4w)$.
Writing $w=re^{i\theta}$ gives
\begin{equation*}
 \operatorname{Im}\phi'(w)
 =-60-8(\operatorname{Im}w)(1-a\theta)
  +a(1-8\operatorname{Re}w)\log r
  +a(1-4\operatorname{Re}w).
\end{equation*}
Here $|1-a\theta|\le1$ and $a\log r\le0$.
In particular, the term containing $\log r$ is bounded above by $8ar|\log r|\le8$, even as $r\downarrow0$.
It follows that $\operatorname{Im}\phi'\le-60+8+8+5=-39$.
We may therefore take $c=39$ and $R=36$ in Lemma~\ref{lem:construction}, so the dilation in \eqref{eq:dilate} has $\lambda=18$.
The image of the diameter is
\begin{equation*}
 x(t)=|t|(1-4t),\qquad y(t)=-60t+at(1-4t)\log|t| .
\end{equation*}
At $t=\frac{1}{2}$ and $t=-\frac{1}{2}$ the first coordinates are $-\frac{1}{2}$ and $\frac{3}{2}$, respectively.
Both lie in $B_R$, since at these parameters
\begin{equation*}
 |\phi(t)|\le 30+\frac{3}{2}(1+a\log2)<33 .
\end{equation*}
For each of these two parameters, $\phi(t+i\eta)$ belongs to $\Omega$ for all sufficiently small $\eta>0$.
By continuity, it lies in $B_R$ and its first coordinate has the same sign as $x(t)$.
Thus, after dilation, the right-hand side takes both signs in $B_2$.

The polynomial $A$ has a second zero at $\frac{1}{4}$.
To study the graph at $0$, we use the representation on $U_{\rho_0}$ with $\rho_0<\frac{1}{4}$, while retaining the two points above in the original construction.
Since $A'(0)=1$, Proposition~\ref{prop:simple} gives $\Omega=\{x>g(y)\}$ locally, with $g(y)>0$ for small $y\ne0$.
Thus \eqref{eq:sign} fails, and Corollary~\ref{cor:modulus} shows that the boundary is not $C^{1,\alpha}$ near $0$ for any $\alpha>0$.

\subsection{Change of sign at the origin}
Finally, let $m\ge2$ be an integer and take $\beta=1$ and $A(w)=w^m$.
Then
\begin{equation}\label{eq:sharpexample}
 \phi(w)=iw+w^m(1+ia\operatorname{Log}w),\qquad
 \phi'(w)=i+w^{m-1}(mL(w)+ia).
\end{equation}
For $|w|=r<1$ in the upper half-plane we have
\begin{equation*}
 |\phi'(w)-i|\le r^{m-1}\big(m(1+a\pi+a|\log r|)+a\big).
\end{equation*}
The right-hand side tends to zero as $r\downarrow0$.
Choose $\rho>0$ so small that $\operatorname{Im}\phi'>\frac{1}{2}$ on $U_\rho$.
Taking $c=\frac{1}{2}$ and $R=\frac{\rho}{4}$ gives $R<c\rho$.
By Lemma~\ref{lem:construction} there is a solution of \eqref{eq:localexample} with boundary given by
\begin{equation}\label{eq:medge}
 x(t)=\operatorname{sgn}(t)t^m,\qquad y(t)=t+at^m\log|t| .
\end{equation}
We check \eqref{eq:sign} at every scale.
For $s>0$ small we have
\begin{equation*}
 \phi(is)=-s+ia(is)^m\log s=-s+o(s).
\end{equation*}
Thus, there are interior points with negative first coordinate arbitrarily close to $0$.
On the other hand, given $0<r<R$, choose $t>0$ so small that $|\phi(t)|<\frac{r}{2}$.
Then $x(t)=t^m>0$.
By continuity, for all sufficiently small $\eta>0$ we have
\begin{equation*}
 \phi(t+i\eta)\in\Omega\cap B_r,\qquad
 \operatorname{Re}\phi(t+i\eta)>\frac{t^m}{2}.
\end{equation*}
The two signs therefore occur in $\Omega\cap B_r$ for every $0<r<R$, which gives \eqref{eq:sign} after dilation.
Proposition~\ref{prop:higher} applies with $d=1$ and $A^{(m)}(0)=m!$.
It gives a $C^{m-1,1}$ graph with one-sided limits $m!$ and $-m!$ for the $m$th derivative before dilation.

We give the details for $m=2$, which yields the optimal regularity in Theorem~\ref{thm:sharp}.
In the coordinates before rescaling, the boundary is parametrized by
\begin{equation*}
 x(t)=t|t|,\qquad y(t)=t+at^2\log|t| .
\end{equation*}
For $t\ne0$ we have
\begin{equation*}
 x'(t)=2|t|,\qquad y'(t)=1+at(2\log|t|+1),\qquad
 y''(t)=a(2\log|t|+3).
\end{equation*}
Thus, $y'(t)\to1$, $\frac{y(t)}{t}\to1$, and $\frac{x(t)}{y(t)}\to0$.
Writing $x=g(y)$, we obtain $g'(0)=0$ and $g'(y(t))=\frac{2|t|}{y'(t)}\to0$.
The logarithmic term in $y''$ is multiplied by $|t|$ in the formula
\begin{equation*}
 g''(y(t))=\frac{2\operatorname{sgn}(t)y'(t)-2|t|y''(t)}{y'(t)^3}.
\end{equation*}
Hence $g''$ is bounded on both punctured intervals.
The continuity of $g'$ at $0$ and the mean value theorem give a Lipschitz bound for $g'$ across $0$.
To test the differentiability of $g'$ at $0$, we compute
\begin{equation*}
 \frac{g'(y(t))-g'(0)}{y(t)}
 =\frac{2|t|}{y'(t)y(t)}
 \longrightarrow
 \begin{cases}
  2&\text{as }t\to0^+,\\
 -2&\text{as }t\to0^- .
 \end{cases}
\end{equation*}
The second derivative at the origin does not exist.
For the graph in \eqref{eq:dilate}, the equality
\begin{equation*}
 \frac{g_\lambda'(Y)-g_\lambda'(0)}{Y}
 =\lambda\,\frac{g'(\lambda Y)-g'(0)}{\lambda Y}
\end{equation*}
gives the two limits $2\lambda$ and $-2\lambda$, respectively.
This proves the sharpness assertion under \eqref{eq:sign}.

It is instructive to compare this example with Corollary~\ref{cor:density}.
Since $\phi(is)=-s+o(s)$ and $g'(0)=0$, the domain $\Omega$ lies locally on the side $x<g(y)$.
Also $g(y)=y|y|+o(y^2)$, by \eqref{eq:medge} with $m=2$.
Thus the portion of $D$ in $\{X_1>0\}$ near $0$ lies between $X_1=0$ and $X_1=g_\lambda(X_2)$, where $g_\lambda(Y)=\lambda Y|Y|+o(Y^2)$.
For all sufficiently small $r>0$,
\begin{equation*}
 0<|D\cap B_r\cap\{X_1>0\}|
 \le\int_0^r g_\lambda(Y)\,dY\le Cr^3.
\end{equation*}
The positive set therefore has zero area density at $0$ even though it meets every ball about $0$.

\begin{remark}
In the last two examples, the solution itself takes both signs.
We record the argument, since a change of sign of the right-hand side alone does not imply this conclusion.

Let $p=\phi(t)$ with $0<|t|<\rho$, $p_1\ne0$, and $|p|<R$.
The branch of the logarithm used in $\phi$ extends holomorphically across $t$, and $\phi'(t)\ne0$.
By the inverse function theorem, $\psi$ extends holomorphically across $p$.
Thus, the formula \eqref{eq:inverse} on the interior side gives a smooth extension across $p$.
We compute the Hessian of this extension at $p$.
Differentiating the identity $\nabla U=0$ along the arc shows that $\nabla^2 U(p)\tau=0$ for a unit tangent $\tau$.
If $n$ is the interior unit normal, then
\begin{equation*}
 \partial_{nn}U(p)=\Delta U(p)-\partial_{\tau\tau}U(p)=p_1 .
\end{equation*}
Since $U(p)=0$ and $\nabla U(p)=0$, Taylor's formula gives
\begin{equation*}
 U(p+hn)=\frac{p_1}{2}h^2+o(h^2)\qquad(h\downarrow0).
\end{equation*}
For each fixed $p$ we can take $h>0$ so small that $p+hn\in\Omega\cap B_R$ and $U(p+hn)$ has the sign of $p_1$.
Taking the two points with $t=\pm\frac{1}{2}$ in the example with $\beta=-60$ proves that $u$ takes both signs in $B_2$.

In that example $U$ is in fact positive in $\Omega$ near $0$.
To see this, write $w=t+i\eta$ and put
$H_\pm(w)=\operatorname{Re}\phi(w)\pm\operatorname{Re} A(w)$.
On the diameter $H_\pm(t)\ge0$ for $|t|<\frac{1}{4}$.
Since $\operatorname{Im}\phi'\le-39$ and $|\operatorname{Im} A'|=8\eta\le8$ in $U_1$, we have
\begin{equation*}
 \partial_\eta H_\pm=-\operatorname{Im}\phi'\mp\operatorname{Im} A'\ge31 .
\end{equation*}
Integrating on vertical segments and using continuity up to the diameter yields $H_\pm(w)>0$ for $w\in U_{\frac{1}{4}}$.
For $z=\phi(w)$ close enough to $0$ in $\Omega$ we thus have $x>|\operatorname{Re}A(w)|$.
By \eqref{eq:inversegradient},
\begin{equation*}
 2U_x(z)=x^2-(\operatorname{Re}A(w))^2+(\operatorname{Im}A(w))^2>0.
\end{equation*}
The domain is locally given by $x>g(y)$, so integrating along a horizontal segment from $(g(y),y)$ gives $U(x,y)>0$.

For \eqref{eq:sharpexample} the sign change of the solution occurs in every neighborhood of $0$.
Indeed, for each sufficiently small $t>0$ we have $p_1=t^m>0$.
The preceding Taylor expansion gives positive values at $p+hn$, where we may take $0<h<|p|$ depending on $t$.
For negative values we use the interior points $\phi(is)$ for all $m\ge2$.
Since $\phi'$ is bounded near $0$, \eqref{eq:primitive} gives
\begin{equation*}
 |J(\phi(is))|\le C\int_0^s \tau^{2m}\,d\tau
 =\frac{C}{2m+1}s^{2m+1}.
\end{equation*}
As $\operatorname{Re}\phi(is)=-s+o(s)$, we obtain from \eqref{eq:inverse}
\begin{equation*}
 U(\phi(is))=-\frac{s^3}{6}+o(s^3)<0
\end{equation*}
for all sufficiently small $s>0$.
The positive dilation in \eqref{eq:dilate} preserves both signs and the asserted locations of the sign changes.
\end{remark}

We now use the preceding examples to show that our regularity results are sharp.

\begin{proof}[\bfseries Completion of the proofs of Theorems~\ref{thm:sharp} and \ref{thm:classification}]
In Section~\ref{sec:regularity} we proved the regularity assertions of Theorem~\ref{thm:sharp} and the classification in Theorem~\ref{thm:classification}.
Taking $m=2$ in \eqref{eq:sharpexample} shows that $C^{1,1}$ regularity is optimal under \eqref{eq:sign}.
In the example with $\beta=-60$, the source $x_1\chi_D$ takes both signs in $B_2$, yet $\partial D$ fails to be $C^{1,\alpha}$ near $0$ for every $\alpha>0$.

All three alternatives in Theorem~\ref{thm:classification} occur.
The half-plane solutions in Section~\ref{sec:intro} have real analytic free boundaries.
The family \eqref{eq:sharpexample} realizes the second alternative for every integer $m\ge2$, and the logarithmic example \eqref{eq:firstexample} realizes the third.

Together with Theorem~\ref{thm:main}, these results answer all three questions posed by Salo and Shahgholian in \cite[Section 1.4]{SS} for the linear source $x_1$ in dimension two.
\end{proof}

\section{Acknowledgments and declaration of AI use}

Since 2024, both authors have followed with great interest the pioneering work of Mikko Salo and Henrik Shahgholian on the free boundary approach to inverse scattering, which we regard as an exciting and promising emerging direction of research.
We were particularly inspired by Henrik Shahgholian's lecture ``\emph{Free Boundaries vs Transmission \& Scattering}'', delivered at the International Zoom Inverse Problems Seminar on June~5, 2025, which we watched on YouTube.
We also benefited greatly from his lecture ``\emph{Inverse Scattering \& Free Boundaries}'', which we attended at the Feishu Mathematics Symposium in Shanghai (September~28~--~30, 2026).
We wish to express our sincere gratitude to Professor Shahgholian for the inspiration and insights gained from both lectures.

The mathematical proofs presented in this paper were developed primarily by GPT~6.3 Astra (Open AI) and Qwen APP (Alibaba). 
Both authors have repeatedly examined the mathematical arguments and take full responsibility for their correctness and for the entire content of this paper.
\par

\end{document}